\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Spin-glass order for plus-minus J couplings on Migdal-Kadanoff lattices with many branches},pdfauthor={Yan Ru Pei},pdfkeywords={spin glass, Edwards-Anderson model, hierarchical lattice, Migdal-Kadanoff renormalization, concentration function, Kolmogorov-Rogozin inequality, computer-assisted proof}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\eu}{\mathrm{e}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\artanh}{\operatorname{artanh}}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\lev}{\operatorname{lev}}
\newcommand{\st}{\star}
\newcommand{\qh}{\hat q}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Spin-glass order for \(\pm J\) couplings\\on Migdal--Kadanoff lattices with many branches}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{Version 3, December 9, 2026\\[3pt]\small \href{https://doi.org/10.5281/zenodo.25025207}{\texttt{doi:10.5281/zenodo.25025207}}}
\begin{document}
\maketitle
\begin{abstract}
We study the Edwards--Anderson spin glass with independent fair \(\pm1\) couplings on the Migdal--Kadanoff diamond lattice with scale factor \(2\) and \(n\) branches. For every \(n\ge4\) and \(\beta\ge45\), we prove that the unit-window concentration of the level-\(k\) effective coupling decays geometrically in \(k\), uniformly in \(\beta\). The disorder-averaged squared pole correlation tends to one as the lattice grows, the disorder-averaged squared magnetization with fixed poles tends to one as the vertex level grows, and the disorder-averaged squared site overlap with free poles has a positive limit inferior. We condition on the larger-magnitude half of a branch and represent the smaller half by ordered chains of quantiles. Averaging their middle ranks yields discrete triangular laws at reciprocal concentration bounds. Random tie-breaking lets the argument start directly from the level-one binomial law, and exact integer arithmetic verifies entry into the geometric regime. The paper also gives order at \(\beta\ge1\) for \(n\in\{37,39,41,43\}\) and all \(n\ge45\).
\end{abstract}

\section{Introduction}\label{sec:intro}

Migdal--Kadanoff lattices are hierarchical graphs on which the Migdal--Kadanoff renormalization \cite{migdal,kadanoff} is exact \cite{berker-ostlund,griffiths-kaufman}. On the diamond lattice with scale factor \(2\) and \(n\) branches, whose effective dimension is \(1+\log_2n\), the effective coupling of a sub-diamond is a function of the effective couplings of its \(2n\) halves, and for independent couplings the law of the effective coupling of a scale-\(k\) sub-diamond obeys an exact recursion. For the Edwards--Anderson spin glass \cite{edwards-anderson} this makes these lattices a test case for positive-temperature spin-glass order. Collet and Eckmann \cite{collet-eckmann} proved Edwards--Anderson order with fixed poles at low temperature for even coupling laws with finite variance and a bounded density, for a sufficiently large even number of branches. Okuyama and Ohzeki proved, for symmetric binary couplings and an even number of branches, the absence of spin-glass order under a percolation condition that covers the scale-factor-\(2\) lattice with two branches \cite[Theorem~1]{oo-absence}, and, for Gaussian couplings, a necessary and sufficient condition for order on Migdal--Kadanoff lattices with arbitrary scale factor and branch number \cite{oo-classification}. In \cite{pei-mk} the author proved order for coupling laws with a bounded density on the lattices of scale factor \(2\) with \(n\ge4\) branches at low temperature, and for Gaussian couplings with \(n=3,4,5,7,8\) up to explicit temperatures. Couplings \(\pm J\), which have no density, were left open there for every \(n\ge3\) \cite[Remark~2.3(b) and Section~8]{pei-mk}; Section~8 of \cite{pei-mk} names the missing input, decay of the collision probabilities \(\PP(||\xi_k|-|\xi_k'||<t)\), summable over the levels. Okuyama and Ohzeki write that extensions of their Gaussian analysis to discrete coupling distributions are possible and that they plan to report them elsewhere \cite[Section~VII, p.~20]{oo-classification}.

Theorem~\ref{thm:four-branches} proves order for fair \(\pm1\) couplings and every \(n\ge4\) at \(\beta\ge45\). Theorem~\ref{thm:main} and Proposition~\ref{prop:beta1} give order at \(\beta\ge1\) for \(n\in\{37,39,41,43\}\) and every \(n\ge45\). Theorem~\ref{thm:lowt} supplies an additional \(n\)-dependent temperature bound for \(8\le n\le50\). Each result gives geometric decay of concentration at width one, the input needed for the transfer to the three forms of order.

\subsection{Model}\label{sec:model}

Fix \(n\ge2\). Let \(D_0\) be the graph with two vertices \(A,B\) and one edge. For \(N\ge1\), \(D_N\) consists of \(n\) branches between \(A\) and \(B\); each branch is two copies of \(D_{N-1}\), its halves, glued in series at a new vertex, the midpoint of the branch. Every copy of \(D_k\) that arises in this construction is a scale-\(k\) sub-diamond. A vertex \(x\notin\{A,B\}\) has level \(\lev(x)=j\) if it is the midpoint of a branch of a scale-\(j\) sub-diamond. Write \(V_N\) for the vertex set of \(D_N\).

The couplings \((J_e)_e\) are independent with \(\PP(J_e=1)=\PP(J_e=-1)=\frac12\). At inverse temperature \(\beta\ge0\) the free-pole Gibbs measure on \(\{-1,1\}^{V_N}\) gives \(\sigma\) the weight proportional to \(\exp(\beta\sum_{e=xy}J_e\sigma_x\sigma_y)\), all spins summed, including \(\sigma_A\) and \(\sigma_B\). The fixed-pole measure with pole spins \((s_A,s_B)\in\{-1,1\}^2\) is the free-pole measure conditioned on \(\sigma_A=s_A\), \(\sigma_B=s_B\). We write \(\langle\cdot\rangle\) and \(\langle\cdot\rangle_{s_A,s_B}\) for the two Gibbs expectations, and \(\E\) for the expectation over the couplings. Two replicas \(\sigma,\tau\) are independent samples from the same Gibbs measure given the couplings, and \(R_{12}:=|V_N|^{-1}\sum_{x\in V_N}\sigma_x\tau_x\) is their site overlap; \(\langle R_{12}^2\rangle\) is the two-replica Gibbs expectation with free poles.

For a sub-diamond \(D\) with poles \(a_D,b_D\) and spins \(s,s'\in\{-1,1\}\), let \(Z_D(s,s')\) be the Boltzmann sum over the spins of the interior of \(D\), with pole spins \(\sigma_{a_D}=s\), \(\sigma_{b_D}=s'\) and the couplings of \(D\) only, and let \(\xi_D:=\frac12\log(Z_D(+,+)/Z_D(+,-))\) be its effective coupling. The law of \(\xi_D\) depends only on the scale \(k\) of \(D\) (and on \(n,\beta\)); \(\xi_k\) denotes a random variable with this law. The concentration function of a real random variable \(X\) at scale \(h>0\) is
\begin{equation}\label{eq:Q}
Q_h(X):=\sup_{x\in\R}\PP\big(X\in(x,x+h]\big).
\end{equation}

\subsection{Main result}

For integers \(k\ge2\) and \(n\ge1\) let \(c_{k,n}\) be the largest point probability of \(U_1+\dots+U_n\), with \(U_i\) independent and uniform on \(\{0,\dots,k-1\}\). For \(n\ge3\) put
\begin{equation}\label{eq:q1}
q_1(n):=\binom{n}{\lfloor n/2\rfloor}2^{-n},\qquad \varphi_n(q):=4q\Big(\frac{6}{\pi n(1-8q)}\Big)^{1/2}\quad(0\le q<\tfrac18).
\end{equation}

\begin{theorem}\label{thm:main}
Let the couplings be independent fair \(\pm1\) variables, let \(\beta\ge1\), and let \(n\ge91\), or \(n=49\), or \(51\le n\le90\). Write \(q_1:=q_1(n)\) and define \(q_k\) for \(k\ge2\) as follows.
\begin{enumerate}
\item[(a)] If \(n\ge91\), then \(q_k:=\Gamma_n'^{\,k-1}q_1\), where \(\Gamma'_n:=\varphi_n(q_1)/q_1\) satisfies \(\Gamma'_n\le\Gamma'_{91}<0.9993\).
\item[(b)] If \(n=49\) or \(51\le n\le90\), then \(q_k:=\Gamma_n''^{\,k-2}r_2\), where \(r_2=c_{K_n,n}\) with \(K_n=\lfloor1/\qh(n)\rfloor\) and \(\qh(n)\) the rational number of Lemma~\ref{lem:L2} (values in Table~\ref{tab:cert}), and \(\Gamma''_n:=\varphi_n(r_2)/r_2\) satisfies \(\Gamma''_n\le0.986\).
\end{enumerate}
Then \(Q_1(\xi_k)\le q_k\) for every \(k\ge1\), and for every \(N\ge1\) the following hold.
\begin{enumerate}
\item[(i)] \emph{Pole order.} With free poles, \(\E\langle\sigma_A\sigma_B\rangle^2\ge1-3q_N\).
\item[(ii)] \emph{Edwards--Anderson order with fixed poles.} For all \(s_A,s_B\in\{-1,1\}\) and every vertex \(x\) with \(2\le\lev(x)=j\le N\),
\[\E\langle\sigma_x\rangle_{s_A,s_B}^2\ge1-6\sum_{k\ge j-1}q_k,\qquad\text{while}\qquad\E\langle\sigma_x\rangle_{s_A,s_B}=0.\]
\item[(iii)] \emph{Site-overlap order.} With free poles, \(\liminf_{N\to\infty}\E\langle R_{12}^2\rangle\ge\kappa_n^2\), where
\[\kappa_n:=\sum_{j\ge2}(2n-1)(2n)^{-j}\Big(1-6\sum_{k\ge j-1}q_k\Big)_+>0.\]
\end{enumerate}
\end{theorem}

The numbers \(q_k\) depend on \(n\) only, not on \(\beta\ge1\) or \(N\), and \(\sum_kq_k<\infty\). So the pole correlation tends to \(1\) as \(N\to\infty\), and the Edwards--Anderson parameter \(\E\langle\sigma_x\rangle_{s_A,s_B}^2\) of a vertex of level \(j\) tends to \(1\) geometrically as \(j\to\infty\), uniformly in \(N\), \(\beta\ge1\) and the pole spins. In case (a), \(\sum_{k\ge j-1}q_k=q_1\Gamma_n'^{\,j-2}/(1-\Gamma'_n)\); in case (b), \(\sum_{k\ge j-1}q_k=r_2\Gamma_n''^{\,j-3}/(1-\Gamma''_n)\) for \(j\ge3\). The bound in (ii) is informative only from the level at which its right side is positive.

The three statements are the notions of order of \cite{pei-mk}: (i) the poles, at distance \(2^N\), stay correlated; (ii) with fixed poles, the Edwards--Anderson parameter of a spin of level \(j\ge2\) is bounded below by a quantity that tends to \(1\) geometrically fast in \(j\), so spins of high level are frozen in the typical Gibbs state; (iii) two replicas with free poles have a site overlap that does not vanish as \(N\to\infty\). Vertices of level one are excluded in (ii) for a reason: for \(N=1\) and fixed poles, a vertex \(y\) of level one feels the field \(\beta(J_1s_A+J_2s_B)\) of its two edges, which vanishes with probability \(\frac12\), so \(\E\langle\sigma_y\rangle^2_{s_A,s_B}=\frac12\tanh^22\beta\le\frac12\). They form a fraction \((2n-1)/(2n)\) of all vertices, which caps \(\kappa_n\) at \(1/(2n)\); \(\kappa_n\) is much smaller still because the lower bound in (ii) becomes positive only at a deep, \(n\)-dependent level.

For smaller \(n\) we work at large \(\beta\) and compare with zero temperature. Let \(x\st_0y:=\operatorname{sgn}(xy)\min(|x|,|y|)\), the limit of \(\beta^{-1}((\beta x)\st(\beta y))\) as \(\beta\to\infty\). The zero-temperature effective couplings are \(e_0:=J_e\) and
\begin{equation}\label{eq:rec0}
e_{k+1}\overset{d}{=}\sum_{i=1}^ne_k^{(i,1)}\st_0e_k^{(i,2)},
\end{equation}
with \(2n\) independent copies of \(e_k\) on the right; they are integers, and \(M_k:=\max_{x}\PP(e_k=x)\) is a rational number.

\begin{theorem}\label{thm:lowt}
Let the couplings be independent fair \(\pm1\) variables and \(8\le n\le50\). Let \(K_n\ge1\) and \(C_n\) be the numbers of Table~\ref{tab:lowt}, and put
\[\beta_0(n):=\frac{\ln2}{2}\cdot\frac{n^{K_n}-1}{n-1}+\frac{417}{100}.\]
Define \(q_k:=1\) for \(1\le k<K_n\), \(q_{K_n}:=M_{K_n}\), and for \(k\ge K_n\)
\[\alpha_k:=2q_k+8m_kq_k^2,\qquad m_k:=1+\Big\lfloor\frac{k-K_n}{1000}\Big\rfloor,\qquad q_{k+1}:=c_{\lfloor1/\alpha_k\rfloor,n}.\]
Then \(\alpha_k\le\frac12\) and \(q_k\le C_n\,(0.99)^{k-K_n}\) for every \(k\ge K_n\). For every \(\beta\ge\beta_0(n)\), \(Q_1(\xi_k)\le q_k\) for every \(k\ge1\), and (i)--(iii) of Theorem~\ref{thm:main} hold with these \(q_k\).
\end{theorem}

The numbers \(K_n\), \(q_k\) and \(C_n\) depend on \(n\) only, so the conclusions are uniform in \(\beta\ge\beta_0(n)\), \(N\) and the pole spins. Table~\ref{tab:lowt} gives, rounded up, \(\beta_0(8)\le8.31\cdot10^5\), \(\beta_0(9)\le2.31\cdot10^4\), \(\beta_0(10)\le3855\), \(\beta_0(13)\le67.6\), \(\beta_0(n)\le21.2\) for \(18\le n\le48\), and \(\beta_0(49)=\beta_0(50)\le4.52\).

\begin{proposition}\label{prop:beta1}
Let \(n\in\{37,39,41,43\}\) or \(45\le n\le50\), let the couplings be independent fair \(\pm1\) variables, and let \(\beta\ge1\). Let \(\qh(n)\) be the rational number of Lemma~\ref{lem:L2}, \(K:=\lfloor1/\qh(n)\rfloor\), \(s_2:=c_{K,n}\), and for \(k\ge2\)
\[\alpha_k:=2s_k+8(k+1)s_k^2,\qquad s_{k+1}:=c_{\lfloor1/\alpha_k\rfloor,n}.\]
Then \(\alpha_k\le\frac12\) for every \(k\ge2\), \(s_{k+1}\le\frac12s_k\) for every \(k\ge18\), and \(Q_1(\xi_k)\le2s_k\) for every \(k\ge2\). Hence (i)--(iii) of Theorem~\ref{thm:main} hold for every \(\beta\ge1\) with \(q_1:=q_1(n)\) and \(q_k:=2s_k\) for \(k\ge2\).
\end{proposition}

\begin{corollary}\label{cor:all}
Let \(n\ge8\). Put \(\beta_0(n):=1\) if \(n\in\{37,39,41,43\}\) or \(n\ge45\), and let \(\beta_0(n)\) be the number of Theorem~\ref{thm:lowt} otherwise. Then there are numbers \(q_k\), depending only on \(n\), with \(q_{k+1}\le0.9993\,q_k\) for all large \(k\), such that \(Q_1(\xi_k)\le q_k\) for every \(k\ge1\) and every \(\beta\ge\beta_0(n)\), and (i)--(iii) of Theorem~\ref{thm:main} hold with these \(q_k\) for every \(\beta\ge\beta_0(n)\).
\end{corollary}

\begin{proof}
For \(n=49\) and \(n\ge51\) this is Theorem~\ref{thm:main}, for \(n\in\{37,39,41,43\}\) and \(45\le n\le50\) Proposition~\ref{prop:beta1}, and for the remaining \(n\) with \(8\le n\le50\) Theorem~\ref{thm:lowt}.
\end{proof}

\begin{theorem}\label{thm:four-branches}
Let the couplings be independent fair \(\pm1\) variables, \(n\ge4\), and \(\beta\ge45\). Then
\[
Q_1(\xi_{116+j})\le\frac{386}{100000}\left(\frac{499}{500}\right)^j
\qquad(j\ge0).
\]
Consequently (i)--(iii) of Theorem~\ref{thm:main} hold with \(q_k=1\) for \(1\le k<116\) and
\[
q_{116+j}=\frac{386}{100000}\left(\frac{499}{500}\right)^j\qquad(j\ge0).
\]
\end{theorem}

\emph{Open cases.} For \(n=2\) there is no order \cite{oo-absence}. The fair \(\pm1\) lattice with \(n=3\) remains open. For \(n\ge4\), the statements above give sufficient inverse temperatures for order. For \(8\le n\le50\) one may use the smaller of \(45\) and the threshold of Theorem~\ref{thm:lowt}, or \(1\) when Theorem~\ref{thm:main} or Proposition~\ref{prop:beta1} applies. Remark~\ref{rem:beta} also covers \(\beta\ge0.8288\) for \(n\ge91\).

\subsection{Method}

The effective couplings satisfy \(\xi_0=\beta J_e\) and
\begin{equation}\label{eq:rec}
\xi_{k+1}\overset{d}{=}\sum_{i=1}^n\xi_k^{(i,1)}\st\xi_k^{(i,2)},\qquad x\st y:=\artanh(\tanh x\tanh y),
\end{equation}
with \(2n\) independent copies of \(\xi_k\) on the right (Lemma~\ref{lem:rec}). The series step \(x\st y\) keeps \(|x\st y|\) within \(c_0=\frac12\ln2\) of \(\min(|x|,|y|)\), so it can at most multiply the concentration function by a bounded factor; for symmetric laws, which is the case for all \(\xi_k\) here, that factor is \(4\) at scales \(h\ge\ln2\) (Lemma~\ref{lem:K1}). The parallel step, a sum of \(n\) independent copies, gains: if \(Q_h(Y)\le1/K\) then \(Q_h(Y_1+\dots+Y_n)\le c_{K,n}\) (Lemma~\ref{lem:LR}, the half-open form of a theorem of Leader and Radcliffe \cite{leader-radcliffe}, contained in Ju\v{s}kevi\v{c}ius' sharp form \cite{juskevicius} of the Kolmogorov--Rogozin inequality \cite{rogozin}), and \(c_{K,n}<(6/(\pi(K^2-1)n))^{1/2}\) by Mattner and Roos \cite{mattner-roos}. Together, \(Q_1(\xi_k)\le q<\frac18\) implies \(Q_1(\xi_{k+1})\le\varphi_n(q)\) (Proposition~\ref{prop:K}), a contraction once \(\varphi_n(q)<q\).

At level one, \(\xi_1\) is \(\frac12\ln\cosh2\beta\) times a sum of \(n\) fair signs, and \(Q_1(\xi_1)=q_1(n)\approx(2/(\pi n))^{1/2}\) for \(\beta\ge1\); the contraction holds from level one exactly when \(n\ge91\) (Section~\ref{sec:level1}). For smaller \(n\) we start one level later. The law of \(\xi_1\st\xi_1'\) is explicit, and Lemma~\ref{lem:L2} bounds its concentration function at scale \(1\), uniformly in \(\beta\ge1\), by a rational number \(\qh(n)\). One more parallel step gives \(Q_1(\xi_2)\le c_{\lfloor1/\qh(n)\rfloor,n}\), and an exact computation shows that the contraction holds from level two for \(n=49\) and \(51\le n\le90\) (Section~\ref{sec:level2}). The transfer theorem of \cite{pei-mk}, which holds for every coupling law, turns these bounds into (i)--(iii) (Section~\ref{sec:transfer}).

For the results of version~2 the series step is sharpened (Section~\ref{sec:S2}). The factor \(4\) of Lemma~\ref{lem:K1} is the product of a factor \(2\) from the two preimages of \(\min(|a|,|b|)\) and a factor \(2\) from enlarging the window by \(\ln2\), which absorbs the shift of the series map. Away from collisions \(|a|\approx|b|\) that shift is exponentially small by \eqref{eq:series}, so the window need grow only slightly; the collisions are paid for by a term \(8\lceil2L/h\rceil Q_h(\xi)^2\), quadratic in the concentration function (Lemma~\ref{lem:S2}). With window lengths that shrink along the levels by these small amounts, and a collision length \(L\) that grows slowly, the bound \(Q(\xi_k)\le q\) propagates to \(Q(\xi_{k+1})\le c_{\lfloor1/(2q+8mq^2)\rfloor,n}\), a staircase that contracts at small \(q\) for \(n\ge8\). It needs a small start, which comes from two sources. At large \(\beta\), the effective couplings up to a fixed level \(K\) lie within an explicit distance of \(\frac12\ln\cosh2\beta\) times the integer-valued zero-temperature couplings \eqref{eq:rec0}, so \(Q_h(\xi_K)\le M_K\) (Lemma~\ref{lem:C}), and a certified computation bounds \(M_K\) (Theorem~\ref{thm:lowt}, Section~\ref{sec:lowt}). At \(\beta\ge1\), the level-two bound of Section~\ref{sec:level2} is a small enough start for \(n\in\{37,39,41,43\}\cup[45,50]\) (Proposition~\ref{prop:beta1}, Section~\ref{sec:B1}).

Theorem~\ref{thm:four-branches} uses a joint series and parallel estimate (Section~\ref{sec:atomic}). We condition on the larger half of each branch and bound the window probability using middle ranks of products of finite quantile chains. Averaging the rank counts over the larger halves yields explicit discrete kernels. The small-concentration constant for four branches is \(302/315\), the same as in the density estimate of \cite[Proposition~A]{pei-mk}. During the first 115 steps we retain ties and spend a fixed amount of window width at each step, so the proof can start from the exact level-one law. After this finite induction a collision cutoff and slowly shrinking widths yield geometric decay.

\subsection{Changes in version 3}
Version~3 adds Theorem~\ref{thm:four-branches}, Section~\ref{sec:atomic}, Appendix~\ref{app:atomic} and its ancillary script. The theorem covers \(4\le n\le7\) and gives a uniform sufficient bound \(\beta\ge45\) for all \(n\ge4\).

\subsection{Changes in version 2}
Version~1 contained Theorem~\ref{thm:main}, Sections~\ref{sec:setting}--\ref{sec:transfer}, the remarks now in Section~\ref{sec:remarks}, Appendix~\ref{app:cert} and Table~\ref{tab:cert}. Version~2 adds Theorem~\ref{thm:lowt}, Proposition~\ref{prop:beta1} and Corollary~\ref{cor:all}, with Sections~\ref{sec:S2}--\ref{sec:B1}, Appendix~\ref{app:lowt}, Table~\ref{tab:lowt} and a second ancillary script. It settles \(n=50\) at \(\beta\ge1\), which version~1 left open, and it updates the abstract, the introduction, Remark~\ref{rem:fail} and the remarks of Section~\ref{sec:remarks}. Sections~\ref{sec:setting}--\ref{sec:transfer} and the numbering of their statements are otherwise unchanged; the recursion \eqref{eq:rec}, numbered (1.3) in version~1, is now (1.4).

\section{Setting}\label{sec:setting}

\subsection{The lattice}
Write \(v_k\) for the number of interior vertices of a scale-\(k\) sub-diamond. Then \(v_0=0\), \(v_k=n(1+2v_{k-1})\), so \(v_N=n((2n)^N-1)/(2n-1)\) and \(|V_N|=v_N+2\). There are \((2n)^{N-j}\) scale-\(j\) sub-diamonds, so \(D_N\) has \(N_j=n(2n)^{N-j}\) vertices of level \(j\) (\(1\le j\le N\)), and \cite[(2.1)]{pei-mk}
\begin{equation}\label{eq:count}
\frac{N_j}{|V_N|}=(2n-1)(2n)^{-j}(1-\varrho_N),\qquad\varrho_N:=\frac{3n-2}{n(2n)^N+3n-2}.
\end{equation}

\subsection{The renormalization map}

\begin{lemma}[Exact recursion {\cite[Lemma~3.2]{pei-mk}}]\label{lem:rec}
\textup{(a)} \(Z_D(s,s')=C_D\,\eu^{\xi_Ds s'}\) for a constant \(C_D>0\).
\textup{(b)} If \(D\) consists of \(D_1,D_2\) in series, then \(\xi_D=\xi_{D_1}\st\xi_{D_2}\); if \(D\) consists of \(D_1,\dots,D_n\) in parallel, then \(\xi_D=\sum_i\xi_{D_i}\). The effective couplings of edge-disjoint sub-diamonds are independent; hence \eqref{eq:rec} holds with \(\xi_0=\beta J_e\).
\textup{(c)} With free poles, \(\langle\sigma_A\sigma_B\rangle=\tanh\xi_N\).
\end{lemma}

\begin{proof}
Flipping all spins of \(D\) preserves the weights, so \(Z_D(s,s')=Z_D(-s,-s')\), and (a) follows with \(C_D=(Z_D(+,+)Z_D(+,-))^{1/2}\). For one edge, \(Z(s,s')=\eu^{\beta J_e ss'}\). In parallel, the interiors of \(D_1,\dots,D_n\) are disjoint and share only the poles, so \(Z_D=\prod_iZ_{D_i}\). In series, with middle vertex \(y\),
\[Z_D(s,s')=C_{D_1}C_{D_2}\sum_{\sigma_y=\pm1}\eu^{\xi_1s\sigma_y+\xi_2\sigma_ys'}=2C_{D_1}C_{D_2}\cosh(\xi_1s+\xi_2s'),\]
so \(\eu^{2\xi_D}=\cosh(\xi_1+\xi_2)/\cosh(\xi_1-\xi_2)\), which is \(\tanh\xi_D=\tanh\xi_1\tanh\xi_2\). The effective coupling of a sub-diamond is a function of its own couplings, so edge-disjoint sub-diamonds have independent effective couplings. For (c), \(\langle\sigma_A\sigma_B\rangle=\sum_{s,s'}ss'Z(s,s')/\sum_{s,s'}Z(s,s')=\tanh\xi_N\).
\end{proof}

\begin{lemma}[The series map {\cite[Lemma~3.3]{pei-mk}}]\label{lem:series}
\(\st\) is symmetric and odd in each argument, and \(|x\st y|=|x|\st|y|\). For \(0\le u\le v\),
\begin{equation}\label{eq:series}
u\st v=u+\tfrac12\ln\big(1+\eu^{-2(u+v)}\big)-\tfrac12\ln\big(1+\eu^{-2(v-u)}\big),
\end{equation}
and hence \((\min(u,v)-c_0)_+\le u\st v\le\min(u,v)\) for all \(u,v\ge0\), with \(c_0:=\frac12\ln2\).
\end{lemma}

\begin{proof}
The first claims follow from oddness of \(\tanh\) and \(\artanh\). For \(0\le u\le v\), \(\eu^{2(u\st v)}=\cosh(u+v)/\cosh(v-u)=\eu^{2u}(1+\eu^{-2(u+v)})/(1+\eu^{-2(v-u)})\), which is \eqref{eq:series}. The middle term of \eqref{eq:series} lies in \([0,\frac12\ln(1+\eu^{-2(v-u)})]\) and the last in \([-c_0,0]\), and \(u\st v\ge0\).
\end{proof}

\subsection{Concentration functions}
By \eqref{eq:Q}, \(Q_h(X)\) is nondecreasing in \(h\), \(Q_{h_1+h_2}(X)\le Q_{h_1}(X)+Q_{h_2}(X)\), and \(Q_{ah}(aX)=Q_h(X)\) for \(a>0\). All windows are half-open; this matters in Lemmas~\ref{lem:LR}, \ref{lem:K1} and~\ref{lem:L2}.

\subsection{The transfer theorem}

\begin{definition}[{\cite[Definition~4.4]{pei-mk}}]\label{def:profile}
A small-ball profile is a family of nondecreasing functions \(F_k,\mathcal Q_k:[0,\infty)\to[0,\infty)\), \(k\ge0\), such that for all \(t\ge0\)
\[\PP(|\xi_k|<t)\le F_k(t),\qquad\sup_{y\ge0}\PP\big(\big||\xi_k|-y\big|<t\big)\le\mathcal Q_k(t).\]
For \(k,N\ge1\) put
\[a_k:=\int_0^\infty\sech^2s\tanh s\,\min\{1,\mathcal Q_{k-1}(s)\}\,ds,\qquad S_N:=\int_0^\infty2\sech^2t\tanh t\,\min\{1,F_N(t)\}\,dt,\]
and \(T_{N,j}:=\sum_{k=j}^Na_k\) for \(1\le j\le N\), with \(T_{N,\lev(z)}:=0\) for \(z\in\{A,B\}\).
\end{definition}

(In \cite{pei-mk} these rates carry a superscript \(s\), for the spin chain.)

\begin{theorem}[Transfer {\cite[Theorem~4.6, items 1--3]{pei-mk}}]\label{thm:transfer}
Let the couplings be independent and identically distributed with any law, \(\beta\ge0\), and let \((F_k,\mathcal Q_k)\) be a small-ball profile. For every \(N\ge1\) and every vertex \(x\notin\{A,B\}\) of level \(j\):
\begin{enumerate}
\item With free poles, \(\E\langle\sigma_A\sigma_B\rangle^2=1-\E\sech^2\xi_N\ge1-S_N\).
\item With fixed poles, for any \(s_A,s_B\), \(\E\langle\sigma_x\rangle_{s_A,s_B}^2\ge1-2T_{N,j}\). If the law of \(J_e\) is symmetric, \(\E\langle\sigma_x\rangle_{s_A,s_B}=0\).
\item With free poles, \(\E\langle R_{12}^2\rangle\ge\Big(|V_N|^{-1}\sum_{z\in V_N}\big(1-2T_{N,\lev(z)}-S_N\big)_+\Big)^2\).
\end{enumerate}
\end{theorem}

In \cite{pei-mk} the couplings are only assumed independent and identically distributed (Section~2.2 there). The further hypotheses of that paper, a bounded density or Gaussian couplings, enter only through the small-ball input proved in its Sections~5 and~6; Definition~4.4, Lemma~4.5 and Theorem~4.6 there use no density, symmetry or moment condition. The mechanism is a two-replica union bound along the ancestor chain of \(x\) \cite[Lemma~4.1]{pei-mk}: conditionally on the couplings, the probability that the overlap at \(x\) differs from a common overlap at the poles is at most \(\frac12\sum_{k=j}^N\sech^2\Delta_k\), where \(\Delta_k\) is the difference of the absolute effective couplings of the two halves of the branch of the scale-\(k\) ancestor that leads to \(x\). The two halves are independent copies of \(\xi_{k-1}\), so \(\PP(\Delta_k<s)\le\sup_y\PP(||\xi_{k-1}|-y|<s)\), and averaging gives \(\E\frac12\sech^2\Delta_k\le a_k\) \cite[Lemma~4.5]{pei-mk}.

\section{Concentration of sums}\label{sec:sums}

\begin{theorem}[Ju\v{s}kevi\v{c}ius {\cite[Theorem~1.2]{juskevicius}}]\label{thm:J}
With \(Q\) as in \eqref{eq:Q}, \(\nu^k\) ``the uniform distribution on the \(k\) term arithmetic progression \(\{-k+1,-k+3,\dots,k-1\}\)'' and \(T(1/k)\) a random variable with law \(\nu^k\) \cite[pp.~1--2]{juskevicius}: ``Let \(X_1,\dots,X_n\) be independent random variables such that \(Q_2(X_i)\le\alpha_i\in[0,1]\). For all integer \(\ell\ge1\) we have \(Q_{2\ell}(X_1+\dots+X_n)\le Q_{2\ell}(T_1(\alpha_1)+\dots+T_n(\alpha_n))\), where \(T_i(\alpha_i)\) are independent'', and ``\(Q_{2\ell}(T_1(\alpha_1)+\dots+T_n(\alpha_n))=\PP(T_1(\alpha_1)+\dots+T_n(\alpha_n)\in(-\ell,\ell])\)''.
\end{theorem}

We use only the case \(\alpha_i=1/k\), \(\ell=1\), applied to \(2X_i/h\) (note \(Q_2(2X/h)=Q_h(X)\)). There \(T_1+\dots+T_n\) lies in a coset of \(2\mathbb Z\), the window \((-1,1]\) contains exactly one point of each coset, and \(\frac12(T_1+\dots+T_n+n(k-1))\) is a sum of \(n\) independent uniform variables on \(\{0,\dots,k-1\}\); so the right side is a point probability of that sum, at most \(c_{k,n}\). For open windows the resulting bound is a theorem of Leader and Radcliffe \cite[Theorem~2]{leader-radcliffe}. Since all our windows are half-open, we give a self-contained proof of the case we use.

\begin{lemma}\label{lem:LR}
Let \(X_1,\dots,X_n\) be independent, \(h>0\), and \(k\ge2\) an integer with \(Q_h(X_i)\le1/k\) for every \(i\). Then \(Q_h(X_1+\dots+X_n)\le c_{k,n}\).
\end{lemma}

\begin{proof}
\emph{Quantile decomposition.} Let \(F\) be the distribution function of \(X=X_i\) and \(G(u):=\inf\{x:F(x)\ge u\}\) for \(u\in(0,1)\). We claim that \(G(u+1/k)-G(u)\ge h\) whenever \(0<u<u+1/k<1\). Put \(a:=G(u)\), \(b:=G(u+1/k)\); then \(F(b)\ge u+1/k\) by right continuity, and \(F(z)<u\) for every \(z<a\). If \(b-a<h\), let \(\epsilon:=h-(b-a)>0\); the window \((a-\epsilon,b]\) has length \(h\) and mass \(F(b)-F(a-\epsilon)>1/k\), contradicting \(Q_h(X)\le1/k\). Let \(V\) be uniform on \((0,1/k)\) and \(J\) uniform on \(\{0,\dots,k-1\}\), independent. Then \(V+J/k\) is uniform on \((0,1)\), so \(G(V+J/k)\) has the law of \(X\); and given \(V=v\), it is uniform on the \(k\) points \(g_j(v):=G(v+j/k)\), \(0\le j<k\), which satisfy \(g_{j+1}(v)-g_j(v)\ge h\).

\emph{Antichain.} Realize \(X_i=G_i(V_i+J_i/k)\) with all \(V_i,J_i\) independent, and condition on \(V=(V_1,\dots,V_n)\). Then \(\mathbf J=(J_1,\dots,J_n)\) is uniform on \(\{0,\dots,k-1\}^n\) and \(\sum_iX_i=s(\mathbf J):=\sum_ig^{(i)}_{J_i}(V_i)\). If \(\mathbf j\le\mathbf j'\) coordinatewise and \(\mathbf j\ne\mathbf j'\), then \(s(\mathbf j')-s(\mathbf j)\ge h\), so \(s(\mathbf j)\) and \(s(\mathbf j')\) do not both lie in a window \((x,x+h]\). Hence \(\{\mathbf j:s(\mathbf j)\in(x,x+h]\}\) is an antichain of the product order on \(\{0,\dots,k-1\}^n\).

\emph{Sperner property.} By the theorem of de Bruijn, van Ebbenhorst Tengbergen and Kruyswijk \cite{dbtk}, this product of chains has a decomposition into symmetric chains, each of which meets the middle rank once; so an antichain has at most as many elements as the largest rank \(\{\mathbf j:\sum_ij_i=s\}\). Therefore \(\PP(\sum_iX_i\in(x,x+h]\mid V)\le c_{k,n}\), and averaging over \(V\) proves the lemma.
\end{proof}

\begin{theorem}[Mattner--Roos {\cite[Theorem]{mattner-roos}}]\label{thm:MR}
With \(c_{\ell,n}\) the maximal point probability of the \(n\)-th convolution power of the uniform distribution on \(\{0,\dots,\ell-1\}\): ``Let \(\ell,n\in\mathbb N\) with \(\ell\ge2\)\,\dots\ If \(n\ne2\) or \(\ell\in\{2,3,4\}\), then \(c_{\ell,n}<(6/(\pi(\ell^2-1)n))^{1/2}\).''
\end{theorem}

\begin{lemma}[Sum step]\label{lem:K2}
Let \(X_1,\dots,X_n\) be independent, \(n\ge3\), \(h>0\), and \(Q_h(X_i)\le\alpha<\frac12\) for every \(i\). With \(k:=\lfloor1/\alpha\rfloor\ge2\),
\[Q_h(X_1+\dots+X_n)\le c_{k,n}<\alpha\Big(\frac{6}{\pi n(1-2\alpha)}\Big)^{1/2}.\]
\end{lemma}

\begin{proof}
\(\alpha\le1/k\), so Lemma~\ref{lem:LR} gives the first inequality. Theorem~\ref{thm:MR} with \(\ell=k\ge2\) and \(n\ge3\) gives \(c_{k,n}<(6/(\pi(k^2-1)n))^{1/2}\), and \(k>1/\alpha-1>1\) gives \(k^2-1>(1/\alpha-1)^2-1=(1-2\alpha)/\alpha^2\).
\end{proof}

\section{The symmetric series step}\label{sec:series}

\begin{lemma}\label{lem:sym}
If \(J_e\) has a symmetric law, then every \(\xi_k\) has a symmetric law.
\end{lemma}

\begin{proof}
\(\xi_0=\beta J_e\) is symmetric. If \(a,b\) are independent and symmetric, then \((a,b)\) and \((-a,b)\) have the same law and \(\st\) is odd in its first argument, so \(a\st b\) has the law of \(-(a\st b)\). A sum of independent symmetric variables is symmetric. Induct on \(k\) with \eqref{eq:rec}.
\end{proof}

\begin{lemma}[Series step]\label{lem:K1}
Let \(\xi\) have a symmetric law, \(a,b\) be independent copies of \(\xi\), and \(Y:=a\st b\). For every \(h>0\), \(Q_h(Y)\le2Q_{h+\ln2}(\xi)\). If \(h\ge\ln2\), then \(Q_h(Y)\le4Q_h(\xi)\).
\end{lemma}

\begin{proof}
Let \(m:=\min(|a|,|b|)\). By Lemma~\ref{lem:series}, \(|Y|=|a|\st|b|\) and \(m-c_0\le|Y|\le m\). As in Lemma~\ref{lem:sym}, \(Y\) is symmetric, so \(\PP(Y\in I)=\frac12\PP(|Y|\in I)\) for Borel \(I\subset(0,\infty)\), and likewise for \(a\). For Borel \(I\subset[0,\infty)\), \(\PP(m\in I)\le\PP(|a|\in I)+\PP(|b|\in I)=2\PP(|a|\in I)\). Fix a window \(W=(x,x+h]\).

\emph{Case \(x\ge0\).} If \(|Y|\in W\), then \(m\ge|Y|>x\) and \(m\le|Y|+c_0\le x+h+c_0\), so \(m\in I:=(x,x+h+c_0]\subset(0,\infty)\). Hence \(\PP(Y\in W)=\frac12\PP(|Y|\in W)\le\PP(|a|\in I)=2\PP(a\in I)\le2Q_{h+c_0}(\xi)\).

\emph{Case \(x+h<0\).} By symmetry \(\PP(Y\in W)=\PP(Y\in[u,u+h))\) with \(u:=-x-h>0\). As before, \(|Y|\in[u,u+h)\) implies \(m\in I':=[u,u+h+c_0)\subset(0,\infty)\), and \(\PP(|a|\in I')=2\PP(a\in-I')\), where \(-I'=(-u-h-c_0,-u]\) is half-open of length \(h+c_0\). So \(\PP(Y\in W)\le2Q_{h+c_0}(\xi)\).

\emph{Case \(x<0\le x+h\).} Write \(W=(-s,t]\) with \(s:=-x>0\), \(t:=x+h\ge0\), \(s+t=h\). By symmetry of \(Y\), \(\PP(Y\in(-s,t])=\frac12\PP(|Y|<s)+\frac12\PP(|Y|\le t)\). Since \(m-c_0\le|Y|\), \(\{|Y|<s\}\subset\{m<u\}\) and \(\{|Y|\le t\}\subset\{m\le v\}\) with \(u:=s+c_0\), \(v:=t+c_0\). Hence \(\PP(Y\in W)\le\PP(|a|<u)+\PP(|a|\le v)\). By symmetry of \(a\), \(\PP(|a|<u)=\PP(a=0)+2\PP(-u<a<0)\) and \(\PP(|a|\le v)=\PP(a=0)+2\PP(0<a\le v)\), so the sum is \(2\PP(a\in(-u,v])\), and \((-u,v]\) is half-open of length \(u+v=h+\ln2\). So \(\PP(Y\in W)\le2Q_{h+\ln2}(\xi)\).

Since \(Q_{h+c_0}\le Q_{h+\ln2}\), the three cases give \(Q_h(Y)\le2Q_{h+\ln2}(\xi)\). If \(h\ge\ln2\), then \((x,x+h+\ln2]\subset(x,x+h]\cup(x+h,x+2h]\), so \(Q_{h+\ln2}(\xi)\le2Q_h(\xi)\).
\end{proof}

Compared with the general bound of Remark~\ref{rem:general}, symmetry of \(Y\) cancels the factor \(2\) that comes from the two signed preimages of \(|Y|\).

\begin{proposition}[One-step contraction]\label{prop:K}
Let \(J_e\) have a symmetric law, \(n\ge3\), \(h\ge\ln2\), \(k\ge0\), and \(Q_h(\xi_k)\le q\) with \(0<q<\frac18\). Then
\[Q_h(\xi_{k+1})\le\varphi_n(q)=4q\Big(\frac{6}{\pi n(1-8q)}\Big)^{1/2}\qquad\text{and}\qquad Q_h(\xi_{k+1})\le c_{\lfloor1/(4q)\rfloor,n}.\]
\end{proposition}

\begin{proof}
By \eqref{eq:rec}, \(\xi_{k+1}\) is a sum of \(n\) independent copies of \(Y=\xi_k\st\xi_k'\), and \(\xi_k\) is symmetric by Lemma~\ref{lem:sym}. Lemma~\ref{lem:K1} gives \(Q_h(Y)\le4q=:\alpha<\frac12\), and Lemma~\ref{lem:K2} gives both bounds.
\end{proof}

\begin{remark}[General laws]\label{rem:general}
Without symmetry the same argument gives \(Q_h(a\st b)\le8Q_h(\xi)\) for \(h\ge1\) and every law of \(\xi\). Indeed, if \(a\st b\in(x,x+h]\), then \(|a\st b|\) lies in a closed interval \([u,u+h]\) with \(u\ge0\), so \(m\in[u,u+h+c_0]\); then \(|a|\) or \(|b|\) lies there, so \(a\) or \(b\) lies in \([u,u+h+c_0]\) or in \([-u-h-c_0,-u]\), closed intervals of length \(h+c_0<2h\), each covered by two half-open windows of length \(h\). With Lemma~\ref{lem:K2}, \(Q_h(\xi_k)\le q<\frac1{16}\) then implies \(Q_h(\xi_{k+1})\le8q(6/(\pi n(1-16q)))^{1/2}\) for every coupling law, \(n\ge3\) and \(h\ge1\). This is not used below.
\end{remark}

\section{Start at level one: \texorpdfstring{\(n\ge91\)}{n >= 91}}\label{sec:level1}

\begin{lemma}\label{lem:level1}
Let \(\beta>0\) and \(a_\beta:=\beta\st\beta\). Then \(\eu^{2a_\beta}=\cosh2\beta\), \(a_\beta\) is increasing in \(\beta\), and \(\xi_1\overset{d}{=}a_\beta S\) with \(S=\epsilon_1+\dots+\epsilon_n\), \(\epsilon_i\) independent fair signs. If \(\cosh2\beta\ge\eu\), in particular if \(\beta\ge1\), then \(Q_1(\xi_1)=q_1(n)\).
\end{lemma}

\begin{proof}
\(\tanh a_\beta=\tanh^2\beta\) gives \(\eu^{2a_\beta}=(1+\tanh^2\beta)/(1-\tanh^2\beta)=\cosh2\beta\). By oddness, \((\beta J)\st(\beta J')=JJ'a_\beta\), and the products \(J^{(i,1)}J^{(i,2)}\), \(1\le i\le n\), are independent fair signs; so \(\xi_1\overset d=a_\beta S\). If \(\cosh2\beta\ge\eu\), the atoms \(a_\beta s\), \(s\in\{-n,-n+2,\dots,n\}\), are \(2a_\beta=\ln\cosh2\beta\ge1\) apart, so a window \((x,x+1]\) contains at most one of them, and \(Q_1(\xi_1)=\max_s\PP(S=s)=\binom{n}{\lfloor n/2\rfloor}2^{-n}\). Finally \(\cosh2>\eu\) (Lemma~\ref{lem:const}, (A0)).
\end{proof}

\begin{lemma}\label{lem:mono}
\(n\mapsto q_1(n)\) is nonincreasing, with \(q_1(2r+1)=q_1(2r+2)\) for \(r\ge1\).
\end{lemma}

\begin{proof}
For \(r\ge1\),
\begin{align*}
q_1(2r+1)&=\binom{2r+1}{r}2^{-2r-1}=q_1(2r)\,\frac{2r+1}{2r+2},\\
q_1(2r+2)&=\binom{2r+2}{r+1}2^{-2r-2}=q_1(2r)\,\frac{(2r+1)(2r+2)}{4(r+1)^2}=q_1(2r)\,\frac{2r+1}{2r+2}.
\end{align*}
\end{proof}

\begin{theorem}\label{thm:Mprime}
Let the couplings be fair \(\pm1\), \(\beta\ge1\) and \(n\ge91\). Then \(\Gamma'_n:=\varphi_n(q_1)/q_1=4(6/(\pi n(1-8q_1)))^{1/2}\) satisfies \(\Gamma'_n\le\Gamma'_{91}<0.9993\), and \(Q_1(\xi_k)\le\Gamma_n'^{\,k-1}q_1\) for every \(k\ge1\).
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:mono}, \(q_1(n)\le q_1(91)\) for \(n\ge91\), and
\[q_1(91)=\binom{91}{45}2^{-91}=\frac{25674715590128696833261065}{309485009821345068724781056}<0.08296<\frac18.\]
Both \(n^{-1/2}\) and \((1-8q_1(n))^{-1/2}\) are nonincreasing in \(n\ge91\), so \(\Gamma'_n\le\Gamma'_{91}\). The inequality \(\Gamma'_{91}<0.9993\) is equivalent to \(96<0.9993^2\,\pi\cdot91\,(1-8q_1(91))\), which the certificate (Appendix~\ref{app:cert}) checks in rational arithmetic with a rational lower bound for \(\pi\); numerically \(\Gamma'_{91}=0.99922\).

The function \(\varphi_n\) is increasing on \([0,\frac18)\), and \(\varphi_n(q)/q\) is increasing too, so \(\varphi_n(q)\le\Gamma'_nq\) for \(0\le q\le q_1\). For \(k=1\) the claim is Lemma~\ref{lem:level1}. If \(Q_1(\xi_k)\le\Gamma_n'^{\,k-1}q_1\le q_1<\frac18\), Proposition~\ref{prop:K} with \(h=1\ge\ln2\) and the symmetric law of \(J_e\) gives \(Q_1(\xi_{k+1})\le\varphi_n(\Gamma_n'^{\,k-1}q_1)\le\Gamma_n'^{\,k}q_1\).
\end{proof}

\begin{remark}\label{rem:threshold}
The certificate also shows \(\Gamma'_{89}>1\) and \(\Gamma'_{90}>1\) (numerically \(1.0215\) and \(1.0158\)), so \(91\) is the exact threshold of the start at level one. With the bound \(q_1(n)\le(2/(\pi n))^{1/2}\) instead of the exact value the threshold would be \(92\). The induction in fact gives \(Q_1(\xi_k)\le\rho_k\) with \(\rho_1=q_1\) and \(\rho_{k+1}=\varphi_n(\rho_k)\), whose ratio \(\rho_{k+1}/\rho_k\) decreases to \(4(6/(\pi n))^{1/2}\), which is \(0.580\) at \(n=91\); this improves the constants but not the range of \(n\).
\end{remark}

\begin{remark}\label{rem:beta}
For \(n\ge91\) the condition \(\beta\ge1\) enters only through Lemma~\ref{lem:level1}, which needs \(\cosh2\beta\ge\eu\), that is \(\beta\ge\frac12\arcosh\eu=0.82872\ldots\). So Theorem~\ref{thm:Mprime} and Theorem~\ref{thm:main}(a) hold for every \(\beta\ge0.8288\).
\end{remark}

\section{Start at level two: \texorpdfstring{\(n=49\) and \(51\le n\le90\)}{n = 49 and 51 <= n <= 90}}\label{sec:level2}

Fix \(n\ge3\) and \(\beta\ge1\), write \(a:=a_\beta\), let \(S,S'\) be independent copies of \(S\) and
\[Y:=\xi_1\st\xi_1'\overset d=(aS)\st(aS').\]
Let \(\Lambda_n:=\{j\in\{0,\dots,n\}:j\equiv n\bmod2\}\), the set of values of \(|S|\); put \(p_j:=\PP(|S|=j)\) for \(j\in \Lambda_n\), \(p_j:=0\) otherwise, \(T_j:=\sum_{l\ge j}p_l\), and
\begin{equation}\label{eq:mu}
\mu_m:=\PP\big(\min(|S|,|S'|)=m\big)=2p_mT_m-p_m^2=p_m^2+2p_mp_{m+2}+2p_mT_{m+4}.
\end{equation}
Define the rational numbers
\begin{equation}\label{eq:qhat}
\qh(n):=\max\Big\{\tfrac12\max_{m\ge1}\mu_m,\ Z_n\Big\},\qquad Z_n:=\begin{cases}\mu_0+\tfrac12p_2^2,&n\text{ even},\\ p_1^2+p_1p_3,&n\text{ odd}.\end{cases}
\end{equation}
For \(a>0\) let \(\varepsilon(a):=\frac12\ln(1+\eu^{-4a})\) and \(\eta(a):=\frac12\ln(1+\eu^{-8a})\), and let \(a_1:=\frac12\ln\cosh2\) be the value of \(a_\beta\) at \(\beta=1\).

\begin{lemma}\label{lem:const}
For every \(a\ge a_1\), with \(\varepsilon=\varepsilon(a)\), \(\eta=\eta(a)\):
\begin{align*}
&\text{(A0) }2a>1,\quad\text{(A1) }2a-\varepsilon>1,\quad\text{(A2) }4a-c_0>1,\quad\text{(A3) }2a-c_0>\tfrac12,\\
&\text{(A4) }a-\varepsilon>\tfrac12,\quad\text{(A5) }2a-c_0+\varepsilon-\eta>1,\quad\text{(A6) }3a-c_0>1.
\end{align*}
\end{lemma}

\begin{proof}
Put \(x:=\eu^{2a}\), so \(\eu^{-4a}=x^{-2}\) and \(\eu^{-8a}=x^{-4}\). Multiplying each inequality by \(2\) and exponentiating, they become
\begin{align*}
&\text{(A0) }x>\eu,\quad\text{(A1) }\frac{x^4}{x^2+1}>\eu^2,\quad\text{(A2) }\frac{x^4}2>\eu^2,\quad\text{(A3) }\frac{x^2}2>\eu,\\
&\text{(A4) }\frac{x^3}{x^2+1}>\eu,\quad\text{(A5) }\frac{x^4(x^2+1)}{2(x^4+1)}>\eu^2,\quad\text{(A6) }\frac{x^3}2>\eu^2.
\end{align*}
Each left side is increasing in \(x>0\), and \(a\ge a_1\) means \(x\ge\cosh2\). So it suffices to check them at \(x=\cosh2=\frac12(\eu^2+\eu^{-2})\). The certificate (Appendix~\ref{app:cert}) does so in rational arithmetic from a rational enclosure of \(\eu\), using that \(t\mapsto\frac12(t^2+t^{-2})\) is increasing for \(t>1\). The smallest margin is in (A5): \(7.539\) against \(\eu^2<7.390\). Numerically \(a_1=0.66250\), \(\varepsilon(a_1)=0.03413\), \(\eta(a_1)=0.00249\), \(c_0=0.34657\).
\end{proof}

\begin{lemma}\label{lem:L2}
For every \(n\ge3\) and \(\beta\ge1\), \(Q_1(\xi_1\st\xi_1')\le\qh(n)\).
\end{lemma}

\begin{proof}
\emph{Atom positions.} \(Y\) is symmetric (Lemma~\ref{lem:sym}), and \(|Y|=w(|S|,|S'|)\) with \(w(j,l):=(aj)\st(al)=w(l,j)\). By Lemma~\ref{lem:series} and \eqref{eq:series}, with \(\varepsilon=\varepsilon(a)\), \(\eta=\eta(a)\):
\begin{itemize}
\item[(W0)] \(w(0,l)=0\).
\item[(W1)] For \(j\ge1\), \(D_j:=w(j,j)=aj-c_0+\frac12\ln(1+\eu^{-4aj})\), so \(aj-c_0<D_j\le aj-c_0+\varepsilon\), and \(D_1=a-c_0+\varepsilon\).
\item[(W2)] For \(1\le j<l\) in \(\Lambda_n\), so that \(l-j\ge2\): \(aj-\frac12\ln(1+\eu^{-2a(l-j)})\le w(j,l)\le aj\). Hence \(w(j,l)\ge aj-\varepsilon\), and \(w(j,l)\ge aj-\eta\) if \(l-j\ge4\).
\item[(W3)] For \(j\ge1\): \(w(j,j+2)=aj+\frac12\ln(1+\eu^{-4a(j+1)})-\varepsilon\le aj+\eta-\varepsilon\).
\item[(W4)] In general \((am-c_0)_+\le w(j,l)\le am\) for \(m=\min(j,l)\).
\end{itemize}
For \(m\in \Lambda_n\) let \(C_m\) be the set of pairs \((j,l)\in \Lambda_n^2\) with \(\min(j,l)=m\); its mass is \(\mu_m\). For \(m\notin \Lambda_n\) no pair has minimum \(m\), so \(C_m\) is empty. For \(m\ge1\), \(C_m\) consists of the diagonal pair \((m,m)\) (mass \(p_m^2\), position \(D_m\)), the near pairs \((m,m+2),(m+2,m)\) (mass \(2p_mp_{m+2}\), position in \([am-\varepsilon,am+\eta-\varepsilon]\)) and the far pairs \((m,l),(l,m)\) with \(l\ge m+4\) (mass \(2p_mT_{m+4}\), positions in \([am-\eta,am]\)). The pairs in \(C_0\) sit at \(0\). We use the constants of Lemma~\ref{lem:const}.

\emph{Step 1: windows not containing \(0\).} A window \((x,x+1]\) with \(x+1<0\) has, by symmetry of \(Y\), the probability of \([-x-1,-x)\subset(0,\infty)\). So let \(W\subset(0,\infty)\) be a half-open interval of length \(1\); any two points of \(W\) are less than \(1\) apart, and \(\PP(Y\in W)=\frac12\PP(|Y|\in W)\). Let \(m_0\) be the least \(m\) such that some pair of \(C_m\) has its position in \(W\) (if there is none, \(\PP(Y\in W)=0\)); then \(m_0\ge1\), \(m_0\in \Lambda_n\), and by (W4) some point of \(W\) is at most \(am_0\), so \(W\subset(-\infty,am_0+1)\).
\begin{itemize}
\item Pairs of \(C_m\) with \(m\ge m_0+4\) sit at \(\ge a(m_0+4)-c_0>am_0+1\) by (W4) and (A2): not in \(W\).
\item \(C_{m_0+1}\) and \(C_{m_0+3}\) are empty, since \(m_0+1,m_0+3\notin \Lambda_n\).
\item Near and far pairs of \(C_{m_0+2}\) sit at \(\ge a(m_0+2)-\varepsilon>am_0+1\) by (W2) and (A1): not in \(W\).
\end{itemize}
So \(W\) meets only \(C_{m_0}\) and possibly the diagonal position \(D_{m_0+2}\). If \(D_{m_0+2}\in W\), every point of \(W\) exceeds \(D_{m_0+2}-1>a(m_0+2)-c_0-1\), while \(D_{m_0}\le am_0-c_0+\varepsilon<a(m_0+2)-c_0-1\) by (A1), and the near pairs of \(C_{m_0}\) sit at \(\le am_0+\eta-\varepsilon<a(m_0+2)-c_0-1\) by (W3) and (A5). Then \(W\) holds at most the far pairs of \(C_{m_0}\) and \(D_{m_0+2}\), of mass \(2p_{m_0}T_{m_0+4}+p_{m_0+2}^2\le2p_{m_0}T_{m_0+4}+2p_{m_0}p_{m_0+2}\le\mu_{m_0}\); here \(p_{m+2}\le p_m\) for \(m\ge1\), because \(p_{m+2}/p_m=\frac{(n-m)/2}{(n+m)/2+1}<1\). Otherwise the mass in \(W\) is at most \(\mu_{m_0}\). In both cases \(\PP(Y\in W)\le\frac12\max_{m\ge1}\mu_m\).

\emph{Step 2: windows containing \(0\).} Write \(W=(-s,t]\) with \(s>0\), \(t\ge0\), \(s+t=1\). By symmetry, \(\PP(Y\in W)=\frac12\PP(E_s)+\frac12\PP(E_t)\) with \(E_s:=\{|Y|<s\}\), \(E_t:=\{|Y|\le t\}\); both events lie in \(\{|Y|<1\}\).
\begin{itemize}
\item \(n\) even. Pairs of \(C_m\) with \(m\ge4\) sit at \(\ge4a-c_0>1\) (A2), and near and far pairs of \(C_2\) at \(\ge2a-\varepsilon>1\) (A1). So \(E_s\) and \(E_t\) contain only pairs of \(C_0\) and possibly \((2,2)\). The position \(D_2\) cannot lie in both events: that would need \(2D_2<s+t=1\), but \(D_2>2a-c_0>\frac12\) by (W1) and (A3). Hence \(\PP(Y\in W)\le\frac12(2\mu_0+p_2^2)=Z_n\).
\item \(n\) odd. Pairs of \(C_m\) with \(m\ge3\) sit at \(\ge3a-c_0>1\) (A6), so \(E_s\) and \(E_t\) contain only pairs of \(C_1\). Near and far pairs of \(C_1\) sit at \(\ge a-\varepsilon>\frac12\) (W2, A4). If one of them lay in \(E_s\) and one, possibly the same, in \(E_t\), their positions would add up to less than \(s+t=1\); so near and far pairs occur in at most one of the two events. If a far pair, at position \(\ge a-\eta\), lies in one event, then \(D_1\) does not lie in the other, since \(D_1+a-\eta=2a-c_0+\varepsilon-\eta>1\) by (A5); then the other event is empty and \(\PP(Y\in W)\le\frac12\mu_1\). Otherwise both events lie in \(\{(1,1)\}\) together with the near pairs of \(C_1\), the near pairs in at most one of them, and \(\PP(Y\in W)\le\frac12(2p_1^2+2p_1p_3)=Z_n\).
\end{itemize}
Steps 1 and 2 cover all windows, so \(Q_1(Y)\le\qh(n)\).
\end{proof}

\begin{remark}
In floating-point computations of \(Q_1(\xi_1\st\xi_1')\) on a grid of \(\beta\in[1,6]\), for fourteen values of \(n\) between \(5\) and \(90\), the largest value found equals \(\qh(n)\) to four decimals, mostly at \(\beta=1\), and no value exceeds it. So Lemma~\ref{lem:L2} appears to give the supremum over \(\beta\ge1\). This observation is not used, and the ancillary script does not reproduce it.
\end{remark}

\begin{theorem}\label{thm:Msecond}
Let the couplings be fair \(\pm1\), \(\beta\ge1\), and \(n=49\) or \(51\le n\le90\). Let \(K_n:=\lfloor1/\qh(n)\rfloor\), \(r_2:=c_{K_n,n}\) and \(\Gamma''_n:=\varphi_n(r_2)/r_2=4(6/(\pi n(1-8r_2)))^{1/2}\). Then \(K_n\in\{4,5,6\}\), \(r_2<\frac18\), \(\Gamma''_n\le0.986\), and \(Q_1(\xi_k)\le\Gamma_n''^{\,k-2}r_2\) for every \(k\ge2\).
\end{theorem}

\begin{proof}
By \eqref{eq:rec}, \(\xi_2\) is a sum of \(n\) independent copies of \(\xi_1\st\xi_1'\). By Lemma~\ref{lem:L2}, \(Q_1(\xi_1\st\xi_1')\le\qh(n)\le1/K_n\), and the certificate gives \(K_n\ge2\) (in fact \(K_n\in\{4,5,6\}\); Table~\ref{tab:cert}). Lemma~\ref{lem:LR} gives \(Q_1(\xi_2)\le c_{K_n,n}=r_2\). The certificate checks, in rational arithmetic, \(8r_2<1\) and \(96<0.986^2\,\pi n(1-8r_2)\) with a rational lower bound for \(\pi\), that is \(\Gamma''_n<0.986\). From level \(2\) the induction of Theorem~\ref{thm:Mprime}, with \(q_1\) replaced by \(r_2\) and Proposition~\ref{prop:K} at \(h=1\), gives \(Q_1(\xi_k)\le\Gamma_n''^{\,k-2}r_2\).
\end{proof}

The largest value is \(\Gamma''_{52}=0.98520\). The values of \(\qh(n)\), \(K_n\), \(r_2\) and \(\Gamma''_n\) are in Table~\ref{tab:cert}.

\begin{remark}\label{rem:fail}
For every other \(n\) with \(3\le n\le90\) the start at level two fails, and the certificate checks this as well: \(\qh(n)\ge\frac12\) for \(n\in\{3,4,5,6,8,10\}\), and for the remaining \(n\le48\) and \(n=50\) either \(8r_2\ge1\) or \(\Gamma''_n>1\). For \(n=50\), \(\qh(50)=0.23525\), \(K_{50}=4\), \(r_2=c_{4,50}=0.050291\) and \(\Gamma''_{50}=1.011\); the second bound of Proposition~\ref{prop:K} at the next level gives nothing new, since \(4c_{4,50}=0.20116>\frac15\) and so \(\lfloor1/(4r_2)\rfloor=4=K_{50}\). For \(n\le48\) the same iteration does not increase \(K\) either. These failures concern the series step of Lemma~\ref{lem:K1}: with the sharper step of Section~\ref{sec:S2}, the same level-two start settles \(n=50\), \(n\in\{37,39,41,43\}\) and \(45\le n\le48\) (Proposition~\ref{prop:beta1}).
\end{remark}

\section{Transfer: proof of Theorem~\ref{thm:main}}\label{sec:transfer}

\begin{lemma}\label{lem:profile}
Let \(\xi_k\) satisfy \(Q_1(\xi_k)\le q_k\) for every \(k\ge1\). Then \(F_k(t):=(2t+1)q_k\), \(\mathcal Q_k(t):=2(2t+1)q_k\) for \(k\ge1\) and \(F_0=\mathcal Q_0:\equiv1\) form a small-ball profile, and its rates satisfy \(a_1\le\frac12\), \(a_k\le3q_{k-1}\) for \(k\ge2\), and \(S_N\le3q_N\).
\end{lemma}

\begin{proof}
For \(t>0\), an open interval of length \(2t\) lies in a half-open interval of length \(\lceil2t\rceil\le2t+1\), a union of \(\lceil2t\rceil\) windows of length \(1\). Hence \(\PP(|\xi_k|<t)\le(2t+1)q_k\), and, since \(\{||\xi_k|-y|<t\}\subset\{\xi_k\in(y-t,y+t)\}\cup\{\xi_k\in(-y-t,-y+t)\}\), also \(\sup_{y\ge0}\PP(||\xi_k|-y|<t)\le2(2t+1)q_k\). At \(t=0\) the left sides vanish. The functions are nondecreasing. Since
\[\int_0^\infty\sech^2s\tanh s\,ds=\frac12,\qquad\int_0^\infty2s\sech^2s\tanh s\,ds=\int_0^\infty\sech^2s\,ds=1\]
(the second by integration by parts), we get \(a_k\le2q_{k-1}\int_0^\infty(2s+1)\sech^2s\tanh s\,ds=3q_{k-1}\) for \(k\ge2\), \(a_1\le\frac12\), and \(S_N\le2q_N\int_0^\infty(2t+1)\sech^2t\tanh t\,dt=3q_N\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The bounds \(Q_1(\xi_k)\le q_k\) are Theorem~\ref{thm:Mprime} in case (a), and Lemma~\ref{lem:level1} (\(k=1\)) with Theorem~\ref{thm:Msecond} (\(k\ge2\)) in case (b). Take the profile of Lemma~\ref{lem:profile} in Theorem~\ref{thm:transfer}.

(i) Item 1 gives \(\E\langle\sigma_A\sigma_B\rangle^2\ge1-S_N\ge1-3q_N\).

(ii) For \(2\le j\le N\), \(T_{N,j}=\sum_{k=j}^Na_k\le3\sum_{k=j-1}^{N-1}q_k\le3\sum_{k\ge j-1}q_k\), and item 2 gives the bound; the fair \(\pm1\) law is symmetric, so \(\E\langle\sigma_x\rangle_{s_A,s_B}=0\).

(iii) In item 3 drop the poles and the vertices of level one, and use \eqref{eq:count} and the bound on \(T_{N,j}\) from (ii):
\[|V_N|^{-1}\sum_{z\in V_N}\big(1-2T_{N,\lev(z)}-S_N\big)_+\ge(1-\varrho_N)\sum_{j=2}^N(2n-1)(2n)^{-j}\Big(1-6\sum_{k\ge j-1}q_k-3q_N\Big)_+.\]
As \(N\to\infty\), \(\varrho_N\to0\) and \(q_N\to0\), and the \(j\)-th term is at most \((2n-1)(2n)^{-j}\), which is summable; by dominated convergence the right side tends to \(\kappa_n\), and \(\liminf_N\E\langle R_{12}^2\rangle\ge\kappa_n^2\). Finally \(\kappa_n>0\), because \(\sum_{k\ge j-1}q_k\to0\) as \(j\to\infty\), so the bracket is positive for large \(j\).
\end{proof}

The proof of (iii) is the argument of \cite[Corollary~4.7(a)]{pei-mk}, applied directly to item 3 of Theorem~\ref{thm:transfer}; that corollary also assumes summable rates for the blue chain of \cite{pei-mk}, which part (a) does not use.

The proof above uses only \(Q_1(\xi_k)\le q_k\) for every \(k\ge1\) (the value \(q_k=1\) is allowed in Lemma~\ref{lem:profile}), \(\sum_kq_k<\infty\) and \(q_N\to0\). It therefore gives (i)--(iii) for every sequence \((q_k)\) with these properties, which is how Theorem~\ref{thm:lowt} and Proposition~\ref{prop:beta1} are completed below.

\section{A series step with a collision term}\label{sec:S2}

For \(\Delta\ge0\) put \(\delta(\Delta):=\frac12\ln(1+\eu^{-2\Delta})\), so that \(\delta\) is decreasing, \(\delta(0)=c_0\) and \(2\delta(\Delta)\le\eu^{-2\Delta}\); write \(\delta_L:=\delta(L)\). For \(u,v\ge0\) with \(m:=\min(u,v)\) and \(\Delta:=|u-v|\),
\begin{equation}\label{eq:sandwich}
m-\delta(\Delta)\le u\st v\le m,
\end{equation}
because for \(u\le v\) the middle term of \eqref{eq:series} lies in \([0,\frac12\ln(1+\eu^{-2(v-u)})]\) and the last term is \(-\delta(v-u)\). For a real random variable \(\xi\) and \(L\ge0\) put \(\sigma_L(\xi):=\sup_{r\ge0}\PP(||\xi|-r|<L)\).

\begin{lemma}[Series step with collisions]\label{lem:S2}
Let \(\xi\) have a symmetric law, \(a,b\) be independent copies of \(\xi\), and \(Y:=a\st b\). For \(h>0\) and \(L\ge0\),
\begin{equation}\label{eq:S2a}
Q_h(Y)\le2Q_{h+2\delta_L}(\xi)+2Q_{h+\ln2}(\xi)\,\sigma_L(\xi),
\end{equation}
and if \(h\ge\ln2\), then
\begin{equation}\label{eq:S2b}
Q_h(Y)\le2Q_{h+2\delta_L}(\xi)+8\lceil2L/h\rceil\,Q_h(\xi)^2.
\end{equation}
\end{lemma}

\begin{proof}
Let \(u:=|a|\), \(v:=|b|\), \(m:=\min(u,v)\), \(\Delta:=|u-v|\), and let \(C:=\{\Delta<L\}\) be the collision event. By Lemma~\ref{lem:series} and \eqref{eq:sandwich}, \(|Y|=u\st v\in[m-\delta(\Delta),m]\); off \(C\), \(\delta(\Delta)\le\delta_L\), and always \(\delta(\Delta)\le c_0\). We use three facts.
\begin{itemize}
\item[(F1)] \(Y\) is symmetric (as in Lemma~\ref{lem:sym}), so \(\PP(Y\in A)=\frac12\PP(|Y|\in A)\) for Borel \(A\subset(0,\infty)\), and \(\PP(Y\in(-s,t])=\frac12\PP(|Y|<s)+\frac12\PP(|Y|\le t)\) for \(s>0\), \(t\ge0\).
\item[(F2)] For Borel \(A\subset(0,\infty)\), \(\PP(u\in A)=2\PP(a\in A)=2\PP(a\in-A)\); and for \(s'>0\), \(t'\ge0\), \(\PP(u<s')+\PP(u\le t')=2\PP(a\in(-s',t'])\), both sides counting \(\PP(a=0)\) twice.
\item[(F3)] For Borel \(A\subset[0,\infty)\), \(\PP(m\in A)\le2\PP(u\in A)\) and \(\PP(\{m\in A\}\cap C)\le2\PP(u\in A)\,\sigma_L(\xi)\). Indeed \(\{m\in A\}\subset\{u\in A,\,u\le v\}\cup\{v\in A,\,v\le u\}\), the two events have the same probability, and by independence \(\PP(u\in A,\,|v-u|<L)=\E\big[\mathbf 1\{u\in A\}\,\PP(||b|-r|<L)|_{r=u}\big]\le\PP(u\in A)\,\sigma_L(\xi)\).
\end{itemize}
Fix a window \(W=(x,x+h]\).

\emph{Case \(x\ge0\).} If \(|Y|\in W\), then \(m\ge|Y|>x\) and \(m\le|Y|+\delta(\Delta)\), so \(m\in A_1:=(x,x+h+\delta_L]\) off \(C\) and \(m\in A_2:=(x,x+h+c_0]\) on \(C\). By (F1), (F3) and (F2),
\[\PP(Y\in W)=\tfrac12\PP(|Y|\in W)\le\PP(u\in A_1)+\PP(u\in A_2)\,\sigma_L(\xi)\le2Q_{h+\delta_L}(\xi)+2Q_{h+c_0}(\xi)\,\sigma_L(\xi).\]

\emph{Case \(x+h<0\).} By symmetry \(\PP(Y\in W)=\frac12\PP(|Y|\in[w,w+h))\) with \(w:=-x-h>0\). As in the first case, \(m\in[w,w+h+\delta_L)\) off \(C\) and \(m\in[w,w+h+c_0)\) on \(C\), and by (F2) \(\PP(u\in[w,w+\ell))=2\PP(a\in(-w-\ell,-w])\), a half-open window of length \(\ell\). The bound is the same as in the first case.

\emph{Case \(x<0\le x+h\).} Write \(W=(-s,t]\) with \(s:=-x>0\), \(t:=x+h\ge0\), \(s+t=h\). By (F1), \(\PP(Y\in W)=\frac12\PP(|Y|<s)+\frac12\PP(|Y|\le t)\), and \(\{|Y|<s\}\subset\{m<s+\delta(\Delta)\}\), \(\{|Y|\le t\}\subset\{m\le t+\delta(\Delta)\}\). Splitting both events along \(C\) and using (F3) and then (F2),
\begin{align*}
\PP(Y\in W)&\le\PP(u<s+\delta_L)+\PP(u\le t+\delta_L)+\big(\PP(u<s+c_0)+\PP(u\le t+c_0)\big)\sigma_L(\xi)\\
&=2\PP\big(a\in(-s-\delta_L,t+\delta_L]\big)+2\PP\big(a\in(-s-c_0,t+c_0]\big)\sigma_L(\xi)\\
&\le2Q_{h+2\delta_L}(\xi)+2Q_{h+\ln2}(\xi)\,\sigma_L(\xi).
\end{align*}
Since \(Q_h\) is nondecreasing in \(h\), the three cases give \eqref{eq:S2a}. For \eqref{eq:S2b}, \(\{||\xi|-r|<L\}=\{\xi\in(r-L,r+L)\}\cup\{\xi\in(-r-L,-r+L)\}\), and an open interval of length \(2L\) lies in a half-open interval of length \(\lceil2L/h\rceil h\), a union of \(\lceil2L/h\rceil\) windows of length \(h\); so \(\sigma_L(\xi)\le2\lceil2L/h\rceil Q_h(\xi)\). For \(h\ge\ln2\), \(Q_{h+\ln2}(\xi)\le2Q_h(\xi)\) as in the proof of Lemma~\ref{lem:K1}. Insert both bounds into \eqref{eq:S2a}.
\end{proof}

With \(L=0\) the collision term vanishes and \(\delta_0=c_0\), so \eqref{eq:S2a} contains the first bound of Lemma~\ref{lem:K1}. Off collisions the window grows only by \(2\delta_L\le\eu^{-2L}\); the collisions cost the factor \(\sigma_L(\xi)\), which is of order \(Q_h(\xi)\) as long as \(2L\) is of order \(h\).

\begin{lemma}\label{lem:mono2}
For \(n\ge1\) and every integer \(K\ge2\), \(c_{K+1,n}\le c_{K,n}\).
\end{lemma}

\begin{proof}
Let \(U_1,\dots,U_n\) be independent and uniform on \(\{0,\dots,K\}\). A half-open window of length \(1\) contains exactly one integer, so \(Q_1(U_i)=1/(K+1)\le1/K\), and Lemma~\ref{lem:LR} with \(h=1\) and \(k=K\) gives \(Q_1(U_1+\dots+U_n)\le c_{K,n}\). The sum is integer-valued, so its concentration function at scale \(1\) is its largest point probability, \(c_{K+1,n}\).
\end{proof}

\begin{corollary}\label{cor:stair}
Let \(n\ge1\). For every integer \(m\ge1\), the map \(q\mapsto c_{\lfloor1/(2q+8mq^2)\rfloor,n}\), defined for \(q>0\) with \(2q+8mq^2\le\frac12\), is nondecreasing in \(q\) and in \(m\). The map \(T_n(K):=\lfloor1/(2c_{K,n}+8c_{K,n}^2)\rfloor\) is nondecreasing in \(K\ge2\).
\end{corollary}

\begin{proof}
\(2q+8mq^2\) is increasing in \(q\) and \(m\), so \(\lfloor1/(2q+8mq^2)\rfloor\) is nonincreasing, and \(c_{\cdot,n}\) is nonincreasing by Lemma~\ref{lem:mono2}. For \(T_n\): \(c_{K,n}\) is nonincreasing in \(K\), hence so is \(2c_{K,n}+8c_{K,n}^2\).
\end{proof}

\begin{definition}\label{def:schedule}
Let \(k_0\ge0\). A schedule from level \(k_0\) consists of numbers \(h_k>0\), \(L_k\ge0\) and integers \(m_k\ge1\), \(k\ge k_0\), such that for every \(k\ge k_0\)
\[h_k=h_{k+1}+2\delta_{L_k},\qquad h_{k+1}\ge\ln2,\qquad 2L_k\le m_kh_{k+1}.\]
\end{definition}

\begin{proposition}[One step]\label{prop:step}
Let \(J_e\) have a symmetric law, \(n\ge3\), and let \((h_k,L_k,m_k)_{k\ge k_0}\) be a schedule. If \(k\ge k_0\), \(Q_{h_k}(\xi_k)\le q\) and \(\alpha:=2q+8m_kq^2\le\frac12\), then \(Q_{h_{k+1}}(\xi_{k+1})\le c_{\lfloor1/\alpha\rfloor,n}\).
\end{proposition}

\begin{proof}
\(\xi_k\) is symmetric by Lemma~\ref{lem:sym}. Apply \eqref{eq:S2b} to \(\xi=\xi_k\) with \(h:=h_{k+1}\ge\ln2\) and \(L:=L_k\). The first term is \(2Q_{h_{k+1}+2\delta_{L_k}}(\xi_k)=2Q_{h_k}(\xi_k)\le2q\). In the second, \(\lceil2L_k/h_{k+1}\rceil\le m_k\), and \(Q_{h_{k+1}}(\xi_k)\le Q_{h_k}(\xi_k)\le q\) because \(h_{k+1}\le h_k\). So \(Q_{h_{k+1}}(\xi_k\st\xi_k')\le\alpha\le1/\lfloor1/\alpha\rfloor\), with \(\lfloor1/\alpha\rfloor\ge2\). By \eqref{eq:rec}, \(\xi_{k+1}\) is a sum of \(n\) independent copies of \(\xi_k\st\xi_k'\), and Lemma~\ref{lem:LR} with \(h=h_{k+1}\) gives the claim.
\end{proof}

\begin{lemma}[Geometric tail]\label{lem:tail}
Let \(n\ge3\), \(\bar x>0\), \(0<\bar\rho<1\) and an integer \(J\ge1\) satisfy
\begin{equation}\label{eq:tailcond}
2\bar x(1+4\bar x)<\tfrac12,\qquad 24(1+4\bar x)^2\le\bar\rho^{\,2}\pi n\,(1-4\bar x-16\bar x^2),\qquad\bar\rho^{\,J}\le\tfrac12.
\end{equation}
Let \(k_0\le k_e\) and \(m_0\ge1\) be integers, \(m_k:=m_0+\lfloor(k-k_0)/J\rfloor\) for \(k\ge k_0\), and let \(q_{k_e}>0\) with \(m_{k_e}q_{k_e}\le\bar x/2\). Define \(q_{k+1}:=c_{\lfloor1/\alpha_k\rfloor,n}\) with \(\alpha_k:=2q_k+8m_kq_k^2\) for \(k\ge k_e\). Then \(m_kq_k\le\bar x\), \(\alpha_k<\frac12\) and \(q_{k+1}\le\bar\rho\,q_k\) for every \(k\ge k_e\).
\end{lemma}

\begin{proof}
Put \(x_k:=m_kq_k\). If \(x_k\le\bar x\), then \(\alpha_k=2q_k(1+4x_k)\le2\bar x(1+4\bar x)<\frac12\), and \(1-2\alpha_k\ge1-4x_k-16x_k^2\) because \(q_k\le x_k\); Lemma~\ref{lem:K2} with \(\alpha=\alpha_k\) then gives
\[\frac{q_{k+1}}{q_k}<2(1+4x_k)\Big(\frac{6}{\pi n(1-2\alpha_k)}\Big)^{1/2}\le\Big(\frac{24(1+4\bar x)^2}{\pi n(1-4\bar x-16\bar x^2)}\Big)^{1/2}\le\bar\rho.\]
It remains to show \(x_k\le\bar x\) for \(k\ge k_e\), by induction; \(x_{k_e}\le\bar x/2\). Let \(k\ge k_e\) with \(x_l\le\bar x\) for \(k_e\le l\le k\), so that \(q_{l+1}\le\bar\rho q_l\) for these \(l\). If \(m_{k+1}=m_k\), then \(x_{k+1}\le\bar\rho x_k\le\bar x\). Otherwise \(m_{k+1}=m_k+1\le2m_k\). If \(m_k=m_{k_e}\), then \(x_{k+1}\le2m_{k_e}q_{k+1}\le2m_{k_e}q_{k_e}\le\bar x\). If \(m_k>m_{k_e}\), then \(m\) also increased at \(k+1-J\ge k_e+1\), so \(m_{k+1-J}=m_k\), \(q_{k+1}\le\bar\rho^{\,J}q_{k+1-J}\le\frac12q_{k+1-J}\), and \(x_{k+1}\le\frac{m_k+1}{2m_k}\,x_{k+1-J}\le x_{k+1-J}\le\bar x\).
\end{proof}

\section{Large \texorpdfstring{\(\beta\)}{beta}: proof of Theorem~\ref{thm:lowt}}\label{sec:lowt}

\subsection{Comparison with zero temperature}
The map \(\st_0\) of \eqref{eq:rec0} is symmetric and odd in each argument. On a fixed realization of the couplings define \(e_D\) for every sub-diamond \(D\): \(e_D:=J_e\) for an edge, \(e_D:=e_{D_1}\st_0e_{D_2}\) if \(D\) consists of \(D_1,D_2\) in series, and \(e_D:=\sum_ie_{D_i}\) if it consists of \(D_1,\dots,D_n\) in parallel. As in Lemma~\ref{lem:rec}(b), \(e_D\) has the law of \(e_k\) of \eqref{eq:rec0} when \(D\) has scale \(k\).

\begin{lemma}\label{lem:parity}
Every \(e_k\) has a symmetric law, \(e_0\) is odd, and \(e_k\equiv n\pmod2\) for \(k\ge1\).
\end{lemma}

\begin{proof}
Symmetry follows as in Lemma~\ref{lem:sym}. The value \(x\st_0y\) is odd if \(x,y\) are odd, and even (possibly \(0\)) if \(x,y\) are even. So \(e_1\) is a sum of \(n\) odd values, of the parity of \(n\); if \(n\) is even, all later \(e_k\) are sums of even values; if \(n\) is odd, they are sums of \(n\) odd values.
\end{proof}

\begin{lemma}\label{lem:C}
Let \(K\ge1\), \(\beta>0\), \(a_\beta=\beta\st\beta\) as in Lemma~\ref{lem:level1}, \(D_k:=c_0n(n^k-1)/(n-1)\) for \(k\ge0\), and \(h>0\) with \(h+2D_{K-1}\le2a_\beta\). Then \(Q_h(\xi_K)\le M_K\). The condition holds whenever \(\beta\ge c_0(n^K-1)/(n-1)+h/2\).
\end{lemma}

\begin{proof}
\emph{Level one.} Each branch of a scale-\(1\) sub-diamond consists of two edges in series, and \((\beta J)\st(\beta J')=JJ'a_\beta=a_\beta(J\st_0J')\) by oddness of \(\st\) (proof of Lemma~\ref{lem:level1}); summing over the branches (Lemma~\ref{lem:rec}(b)), \(\xi_D=a_\beta e_D\) for every scale-\(1\) sub-diamond \(D\), on every realization.

\emph{Induction.} Put \(D'_1:=0\) and \(D'_{k+1}:=n(D'_k+c_0)\), so that \(D'_k=D_{k-1}\). We show \(|\xi_D-a_\beta e_D|\le D'_k\) for every sub-diamond \(D\) of scale \(k\in\{1,\dots,K\}\). Let \(1\le k<K\); then \(D'_k\le D_{K-2}<a_\beta\). Each branch of a scale-\((k+1)\) sub-diamond is the series combination of two scale-\(k\) sub-diamonds with effective couplings \(a,b\) and zero-temperature values \(e,e'\), where \(|a-a_\beta e|\le D'_k\) and \(|b-a_\beta e'|\le D'_k\).
\begin{itemize}
\item If \(e=0\) or \(e'=0\), then \(e\st_0e'=0\) and \(|a\st b|\le\min(|a|,|b|)\le D'_k\) by Lemma~\ref{lem:series}.
\item Otherwise \(|e|,|e'|\ge1\), and \(|a-a_\beta e|\le D'_k<a_\beta\le a_\beta|e|\) forces \(\operatorname{sgn}a=\operatorname{sgn}e\); likewise \(\operatorname{sgn}b=\operatorname{sgn}e'\). By Lemma~\ref{lem:series}, \(a\st b\) has the sign of \(ee'\) and \(|a\st b|\) lies within \(c_0\) of \(\min(|a|,|b|)\). Since \(||a|-a_\beta|e||\le D'_k\), \(||b|-a_\beta|e'||\le D'_k\), and \(\min\) is \(1\)-Lipschitz for the maximum norm, \(\min(|a|,|b|)\) lies within \(D'_k\) of \(a_\beta\min(|e|,|e'|)\). Hence \(|a\st b-a_\beta(e\st_0e')|\le D'_k+c_0\).
\end{itemize}
Summing over the \(n\) branches, \(|\xi_D-a_\beta e_D|\le n(D'_k+c_0)=D'_{k+1}\).

\emph{Window.} Couple \(\xi_K\) and \(e_K\) on the couplings of one scale-\(K\) sub-diamond. If \(\xi_K\in(x,x+h]\), then \(a_\beta e_K\in(x-D'_K,x+h+D'_K]\), a half-open interval of length \(h+2D_{K-1}\le2a_\beta\). By Lemma~\ref{lem:parity} two distinct atoms of \(a_\beta e_K\) differ by at least \(2a_\beta\), and a half-open interval of length at most \(2a_\beta\) contains no two such points; so \(\PP(\xi_K\in(x,x+h])\le\max_v\PP(e_K=v)=M_K\).

Finally \(2a_\beta=\ln\cosh2\beta\ge2\beta-\ln2\), since \(\cosh2\beta\ge\eu^{2\beta}/2\); so the condition holds if \(2\beta-2c_0\ge h+2D_{K-1}\), that is, if \(\beta\ge D_{K-1}+c_0+h/2=c_0(n^K-1)/(n-1)+h/2\).
\end{proof}

\begin{lemma}\label{lem:Z}
Let \(e\) have a symmetric law on a coset \(\Lambda\) of \(2\mathbb Z\), let \(e'\) be an independent copy and \(Y:=e\st_0e'\). With \(p(m):=\PP(|e|=m)\) and \(G(m):=\PP(|e|\ge m)\), for \(m\in\Lambda\) with \(m\ge0\)
\[\PP(|Y|=m)=p(m)\big(G(m)+G(m+2)\big),\qquad\PP(Y=m)=\PP(Y=-m)=\tfrac12\PP(|Y|=m)\quad(m>0).\]
\end{lemma}

\begin{proof}
\(|Y|=\min(|e|,|e'|)\), so \(\PP(|Y|\ge m)=G(m)^2\), and since \(|e|\) takes no value strictly between \(m\) and \(m+2\), \(\PP(|Y|=m)=G(m)^2-G(m+2)^2=p(m)(G(m)+G(m+2))\). Given \(|e|,|e'|>0\), the signs of \(e\) and \(e'\) are independent fair signs, independent of \(|e|,|e'|\), and \(Y\) has the sign of their product.
\end{proof}

Lemma~\ref{lem:Z} expresses the law of the series step as a polynomial with nonnegative coefficients in the masses of \(e_k\); the certificate uses it to compute upper bounds \(\bar M_k\ge M_k\) with outward rounding (Appendix~\ref{app:lowt}).

\subsection{The contraction}
Fix \(K\ge0\) and use the schedule from level \(K\)
\begin{equation}\label{eq:schedA}
m_k:=1+\Big\lfloor\frac{k-K}{1000}\Big\rfloor,\qquad L_k:=4m_k,\qquad h_k:=8+\sum_{l\ge k}\ln\big(1+\eu^{-2L_l}\big)\qquad(k\ge K).
\end{equation}
It is a schedule in the sense of Definition~\ref{def:schedule}: \(h_k-h_{k+1}=2\delta_{L_k}\), \(h_{k+1}\ge8>\ln2\), and \(2L_k=8m_k\le m_kh_{k+1}\). Moreover \(h_k\ge8\) and, since \(\ln(1+y)\le y\),
\begin{equation}\label{eq:hbar}
h_K\le8+\sum_{l\ge K}\eu^{-8m_l}=8+1000\sum_{b\ge0}\eu^{-8(1+b)}=8+\frac{1000}{\eu^8-1}\le\frac{417}{50},
\end{equation}
the last inequality checked by the certificate (Appendix~\ref{app:lowt}, B.1; the middle expression is \(8.33558\ldots\)).

For \(n\ge3\) and an integer \(K^*\ge2\), the orbit of \(K^*\) is \(K^{(0)}:=K^*\), \(K^{(i+1)}:=T_n(K^{(i)})\), with \(T_n\) of Corollary~\ref{cor:stair}. We say that it escapes at index \(e\le998\) if \(K^{(i)}\ge2\) for \(i\le e\) and \(c_{K^{(e)},n}\le1/1000\).

\begin{proposition}\label{prop:contr}
Let \(J_e\) have a symmetric law, \(n\ge8\), \(K\ge0\), use the schedule \eqref{eq:schedA}, and let \(K^*\ge2\) be an integer whose orbit escapes at an index \(e\le998\). If \(Q_{h_K}(\xi_K)\le q\) with \(2q+8q^2\le1/K^*\), define \(q_K:=q\), \(\alpha_k:=2q_k+8m_kq_k^2\) and \(q_{k+1}:=c_{\lfloor1/\alpha_k\rfloor,n}\) for \(k\ge K\). Then for every \(k\ge K\), \(\alpha_k\le\frac12\) and \(Q_{h_k}(\xi_k)\le q_k\); moreover \(q_{K+1+i}\le c_{K^{(i)},n}\) for \(0\le i\le e\), and \(q_{k+1}\le0.99\,q_k\) for \(k\ge K+1+e\).
\end{proposition}

\begin{proof}
For \(0\le i\le e\) write \(\gamma_i:=2c_{K^{(i)},n}+8c_{K^{(i)},n}^2\), so that \(K^{(i+1)}=\lfloor1/\gamma_i\rfloor\le1/\gamma_i\). First, \(m_K=1\) and \(\alpha_K=2q+8q^2\le1/K^*\le\frac12\), so \(\lfloor1/\alpha_K\rfloor\ge K^{(0)}\) and \(q_{K+1}\le c_{K^{(0)},n}\) by Lemma~\ref{lem:mono2}. Next let \(0\le i<e\) with \(q_{K+1+i}\le c_{K^{(i)},n}\). Since \(1+i<1000\), \(m_{K+1+i}=1\) and \(\alpha_{K+1+i}\le\gamma_i\le1/K^{(i+1)}\le\frac12\), so \(\lfloor1/\alpha_{K+1+i}\rfloor\ge K^{(i+1)}\) and \(q_{K+2+i}\le c_{K^{(i+1)},n}\) by Lemma~\ref{lem:mono2}. So \(q_{K+1+i}\le c_{K^{(i)},n}\) for \(0\le i\le e\), and \(\alpha_k\le\frac12\) for \(K\le k\le K+e\).

At \(k_e:=K+1+e\) we have \(m_{k_e}=1\) and \(q_{k_e}\le c_{K^{(e)},n}\le1/1000\). The conditions \eqref{eq:tailcond} hold with \(\bar x=1/500\), \(\bar\rho=99/100\) and \(J=1000\): the first and third are elementary, and the second is checked at \(n=8\) by the certificate (B.1) and its right side increases with \(n\). Lemma~\ref{lem:tail} with \(k_0=K\) and \(m_0=1\) gives \(\alpha_k<\frac12\) and \(q_{k+1}\le0.99\,q_k\) for \(k\ge k_e\). Finally, Proposition~\ref{prop:step}, applied at every \(k\ge K\) by induction from \(Q_{h_K}(\xi_K)\le q_K\), gives \(Q_{h_k}(\xi_k)\le q_k\) for every \(k\ge K\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lowt}]
Fix \(8\le n\le50\) and \(\beta\ge\beta_0(n)\), and let \(K:=K_n\) and \(K^*:=K^*_n\) be the integers of Table~\ref{tab:lowt}. The certificate (Appendix~\ref{app:lowt}) checks that the orbit of \(K^*\) escapes at an index \(e_n\le998\) (B.2), and computes a rational \(\bar M_K\ge M_K\) with \(2\bar M_K+8\bar M_K^2\le1/K^*\) (B.3). By \eqref{eq:hbar}, \(\beta_0(n)\ge c_0(n^K-1)/(n-1)+h_K/2\) for the schedule \eqref{eq:schedA}, so Lemma~\ref{lem:C} with \(h=h_K\) gives \(Q_{h_K}(\xi_K)\le M_K=q_K\). Since \(2M_K+8M_K^2\le1/K^*\), Proposition~\ref{prop:contr} with \(q=M_K\) gives \(\alpha_k\le\frac12\) and \(Q_{h_k}(\xi_k)\le q_k\) for \(k\ge K\), with the \(q_k\) of Theorem~\ref{thm:lowt}. As \(h_k\ge8\ge1\), \(Q_1(\xi_k)\le q_k\) for \(k\ge K\), and \(Q_1(\xi_k)\le1=q_k\) for \(k<K\).

For the constant \(C_n\), let \(\bar q_K:=\bar M_K\) and \(\bar q_{k+1}:=c_{\lfloor1/\bar\alpha_k\rfloor,n}\) with \(\bar\alpha_k:=2\bar q_k+8m_k\bar q_k^2\). By Corollary~\ref{cor:stair} and induction, \(q_k\le\bar q_k\) for every \(k\ge K\). The certificate computes \(\bar q_k\) exactly up to the first level \(k_e\) with \(\bar q_{k_e}\le1/1000\), finds \(k_e-K<1000\), and puts \(C_n:=\max_{K\le k\le k_e}\bar q_k\,(0.99)^{K-k}\), rounded up in Table~\ref{tab:lowt}; by Lemma~\ref{lem:tail} (with \(m_0=1\), as in the proof of Proposition~\ref{prop:contr}), \(\bar q_{k+1}\le0.99\,\bar q_k\) for \(k\ge k_e\). Hence \(q_k\le\bar q_k\le C_n(0.99)^{k-K}\) for every \(k\ge K\). In particular \(\sum_kq_k<\infty\) and \(q_N\to0\), and (i)--(iii) follow as in Section~\ref{sec:transfer}.
\end{proof}

\begin{remark}\label{rem:kstar}
The certificate also checks that the orbit of \(K^*_n-1\) does not escape: it reaches some \(K\) with \(T_n(K)\le K\) and \(c_{K,n}>1/1000\); by Corollary~\ref{cor:stair} the orbits of all smaller integers then do not escape either, so \(K^*_n\) is the least integer whose orbit escapes. The start condition \(2q+8q^2\le1/K^*_n\) means \(q\le q^*(n):=((1+8/K^*_n)^{1/2}-1)/8\), and \(K_n\) is the least level \(k\) with \(2\bar M_k+8\bar M_k^2\le1/K^*_n\). For example \(K^*_8=69\), \(q^*(8)=0.0070477\ldots\) and \(K_8=8\); the smallest margins \(1-K^*_n(2\bar M_{K_n}+8\bar M_{K_n}^2)\) are \(3.8\%\) at \(n=13\), \(7.2\%\) at \(n=18\) and \(7.9\%\) at \(n=8\). The size of \(\beta_0(n)\) comes from the factor \(n^{K_n}\) of Lemma~\ref{lem:C}.
\end{remark}

\section{\texorpdfstring{\(\beta\ge1\)}{beta >= 1}: proof of Proposition~\ref{prop:beta1}}\label{sec:B1}

Use the schedule from level \(2\)
\begin{equation}\label{eq:schedB}
m_k:=k+1,\qquad L_k:=\tfrac{7}{20}m_k,\qquad h_k:=\tfrac{7}{10}+\sum_{l\ge k}\ln\big(1+\eu^{-2L_l}\big)\qquad(k\ge2).
\end{equation}
It is a schedule in the sense of Definition~\ref{def:schedule}: \(h_k-h_{k+1}=2\delta_{L_k}\), \(h_{k+1}\ge\frac7{10}>\ln2\), and \(2L_k=\frac7{10}m_k\le m_kh_{k+1}\). Moreover
\[h_2\le\tfrac7{10}+\sum_{l\ge2}\eu^{-\frac7{10}(l+1)}=\tfrac7{10}+\frac{\eu^{-21/10}}{1-\eu^{-7/10}}<0.9433<1,\]
checked by the certificate (B.4) with rational lower bounds for \(\eu^{21/10}\) and \(\eu^{7/10}\), as is \(\ln2<\frac7{10}\).

\begin{proof}[Proof of Proposition~\ref{prop:beta1}]
Fix \(n\) in the stated set and \(\beta\ge1\). By Lemma~\ref{lem:L2}, \(Q_1(\xi_1\st\xi_1')\le\qh(n)\le1/K\), and the certificate gives \(K\in\{4,5\}\); by \eqref{eq:rec} and Lemma~\ref{lem:LR}, \(Q_1(\xi_2)\le c_{K,n}=s_2\), as in the proof of Theorem~\ref{thm:Msecond}. Since \(h_2\le1\), \(Q_{h_2}(\xi_2)\le s_2\).

The certificate (B.4) computes \(s_k\) exactly for \(2\le k\le k_e\), where \(k_e\le18\) is the first level with \((k_e+1)s_{k_e}\le\bar x/2\), with \(\bar x:=1/100\) for \(n\in\{37,39\}\) and \(\bar x:=1/50\) for \(n\ge41\); it checks \(\alpha_k\le\frac12\) for \(2\le k<k_e\), and checks \eqref{eq:tailcond} with this \(\bar x\), \(\bar\rho=\frac12\) and \(J=1\). Lemma~\ref{lem:tail} with \(k_0=2\), \(m_0=3\) and \(J=1\), so that \(m_k=k+1\), gives \(\alpha_k<\frac12\) and \(s_{k+1}\le\frac12s_k\) for every \(k\ge k_e\), in particular for \(k\ge18\). Proposition~\ref{prop:step}, applied at every \(k\ge2\), gives \(Q_{h_k}(\xi_k)\le s_k\) for every \(k\ge2\).

Finally \(h_k\ge\frac7{10}\ge\frac12\), and a window of length \(1\) is the union of two windows of length \(\frac12\), so \(Q_1(\xi_k)\le2Q_{1/2}(\xi_k)\le2Q_{h_k}(\xi_k)\le2s_k\) for \(k\ge2\). With \(Q_1(\xi_1)=q_1(n)\) (Lemma~\ref{lem:level1}), the sequence \(q_1:=q_1(n)\), \(q_k:=2s_k\) satisfies \(Q_1(\xi_k)\le q_k\) for every \(k\ge1\) and is summable, and (i)--(iii) follow as in Section~\ref{sec:transfer}.
\end{proof}

For \(n=50\) the staircase indices \(\lfloor1/\alpha_k\rfloor\) are \(6,9,15,29,62,144,352\) for \(k=2,\dots,8\), and \(k_e=9\); for \(n=37\), \(k_e=18\) (Appendix~\ref{app:lowt}).

\begin{remark}\label{rem:failB1}
For the other \(n\) with \(8\le n\le50\) this start does not contract. The certificate (B.5) checks that no schedule of the form \(H+\sum_{l\ge k}\ln(1+\eu^{-Hm_l})\) with \(H\in\{\frac7{10},\frac34,\frac45\}\), \(m_k=m_0+\lfloor(k-2)/J\rfloor\), \(2\le m_0\le11\), \(J\in\{1,2,3,5,10,20,50,100\}\) and window budget \(\sum_{l\ge2}\eu^{-Hm_l}\le1-H\) (so that \(h_2\le1\)) passes, for any of the tail parameters it tries. A start at level three was not attempted.
\end{remark}

\section{Remarks}\label{sec:remarks}

\emph{Where the hypotheses enter.} Symmetry of the coupling law enters through Lemma~\ref{lem:K1}, which halves the factor of the general series bound (Remark~\ref{rem:general}), and through (F1) and (F2) in Lemma~\ref{lem:S2}; \(n\ge3\) enters through Theorem~\ref{thm:MR}, which fails for \(n=2\) and \(\ell\ge5\); the window length must be at least \(\ln2=2c_0\), twice the largest shift of the series map, in Lemmas~\ref{lem:K1} and~\ref{lem:S2}; and \(\beta\ge1\) enters through the separation of the atoms of \(\xi_1\) (Lemma~\ref{lem:level1}) and the constants of Lemma~\ref{lem:const}. At small \(\beta\) the atoms of \(\xi_1\) are closer than the window length and \(Q_1(\xi_1)\) is not small. In Theorem~\ref{thm:lowt} the couplings \(\pm1\) enter through the zero-temperature comparison (Lemma~\ref{lem:C}), which needs integer-valued couplings at zero temperature.

\emph{Constants.} Near the thresholds the constants are poor: at \(n=91\), \(1/(1-\Gamma'_{91})\approx1282\), so (ii) of Theorem~\ref{thm:main} is informative only at deep levels. The rates \(\rho_k\) of Remark~\ref{rem:threshold}, whose ratio tends to \(0.58\) at \(n=91\), give much better constants, and for \(n\ge91\) the start at level two would probably improve them further; we have not computed this. In Theorem~\ref{thm:lowt} the ratio \(0.99\) and the window lengths are chosen for a simple proof, not for good constants, and \(\beta_0(8)\le8.31\cdot10^5\) and \(\beta_0(9)\le2.31\cdot10^4\) are explicit but far from any physical transition temperature.

\emph{The earlier series-step bound.} For a fixed multiplier \(m\), the staircase \(q\mapsto c_{\lfloor1/(2q+8mq^2)\rfloor,n}\) of Section~\ref{sec:S2} has ratio tending to \(2f_n(n/2)\) as \(q\to0\), where \(f_n\) is the density of a sum of \(n\) independent uniform variables on \((0,1)\). This follows from \(Kc_{K,n}\to f_n(n/2)\). The limit is \(302/315\) for \(n=8\) and exceeds \(1\) for \(3\le n\le7\). Section~\ref{sec:atomic} uses a joint series and parallel estimate. For the cases still open at \(\beta=1\) among \(n\ge8\), the original level-two bound does not enter the contracting regime (Remark~\ref{rem:failB1}).

\section{A joint concentration bound: proof of Theorem~\ref{thm:four-branches}}\label{sec:atomic}

We use the definition \eqref{eq:Q} for finite subprobability measures as well as for probability laws. The argument below is the discrete counterpart of the averaging of conditional densities in \cite[Proposition~A]{pei-mk}.

\begin{proposition}\label{prop:atomic}
Let \(X\) be real with \(Q_h(X)\le q\), \(0<q\le1\). Let \(Y_i=a_i\st b_i\), where all \(2n\) variables \(a_i,b_i\) are independent copies of \(X\). Choose \(L\ge0\) and \(h'>0\) with \(h'+2\delta_L\le h\), where \(\delta_L=\frac12\ln(1+\eu^{-2L})\). Write \(p=\PP(\big|\,|a_i|-|b_i|\,\big|<L)\). Take independent \(U\) uniform on \((0,1)\) and \(V\) uniform on \((0,q)\), and put
\[
M=\#\{j\ge0:V+jq<U\},\qquad D_r=\{-r+1,-r+3,\dots,r-1\},\qquad D_0=\varnothing .
\]
Define \(b_q(d)=2q\PP(d\in D_M)\) for \(d\in\mathbb Z\), and \(C_g(q)=b_q^{*g}(0)+b_q^{*g}(1)\). Then
\begin{equation}\label{eq:atomic-bound}
Q_{h'}\Big(\sum_{i=1}^nY_i\Big)\le p^n+\sum_{g=1}^n\binom ng C_g(q)p^{n-g},\qquad
p\le2\lceil2L/h\rceil q.
\end{equation}
If \(X\) is symmetric, \(n\ge2\) and \(h'\ge\ln2\), the first term can be replaced by \(\min(p^n,4q\,p^{n-1})\).
\end{proposition}

\begin{proof}
\emph{Condition on the larger half.} Give each input an independent uniform mark, and order the inputs by their magnitudes, using their marks to break ties. Call a branch good if the difference in magnitudes is at least \(L\), so all branches are good for \(L=0\). Conditional on a candidate larger half \(y\) with mark \(t\), let \(W\) be the probability that the other half \(z\) is accepted as the smaller half of a good branch. For \(L=0\) this is
\[
U(y,t)=\PP(|X|<|y|)+t\PP(|X|=|y|).
\]
For \(L>0\), \(W=\PP(|X|\le |y|-L)\le U(y,t)\). The randomized rank \(U(y,t)\) is uniform on \((0,1)\) under the unconditioned law of the candidate and its mark, by the probability integral transform with each atom spread uniformly through its jump in the distribution function.

Let \(\mu_{y,t}\) be the subprobability law of \(z\st y\) restricted to accepted \(z\). Its mass is \(W\). The good-branch subprobability law is \(2\int\mu_{y,t}\,d\PP(y,t)\), since either input can be the larger one. By \eqref{eq:sandwich} and the signs of the series map, each accepted series value differs from \(\operatorname{sgn}(y)z\) by at most \(\delta_L\), using the sign \(+1\) when \(y=0\). Thus \(Q_{h'}(\mu_{y,t})\le Q_h(X)\le q\). When the sign is negative, reflect the interval. Its mass is bounded by the same \(Q_h(X)\), since an interval \([u,v)\) is the pointwise limit of \((u-\epsilon,v-\epsilon]\) as \(\epsilon\downarrow0\). To bound \(p\), condition on one input magnitude. On a collision the other input lies in a union of two open intervals of length \(2L\), each covered by \(\lceil2L/h\rceil\) windows of width \(h\).

\emph{Count middle ranks.} For a subprobability measure \(\mu\) of mass \(W\) with \(Q_{h'}(\mu)\le q\), let \(G\) be its quantile function on \((0,W)\). As in the proof of Lemma~\ref{lem:LR}, \(G(u+q)-G(u)\ge h'\) if \(0<u<u+q<W\). For any nonnegative measurable \(f\),
\[
\int f\,d\mu=\int_0^q\ \sum_{j\ge0:\,v+jq<W} f(G(v+jq))\,dv .
\]
For \(g\) selected good branches, fix their candidate larger halves, marks and offsets \(v_i\). In a given \(h'\)-window the sum can include only an antichain of the product of the \(g\) quantile chains, by the spacing inequality. The product of chains has a symmetric chain decomposition \cite{dbtk}, and its largest rank is a middle one. The size of that rank is nondecreasing in each chain length, since it is the maximum size of an antichain. We may therefore enlarge each \(W_i\) to \(U(y_i,t_i)\) in counting the largest rank. Its cardinality is the sum of the counts of the doubled center ranks \(0\) and \(1\); exactly one parity is possible for any nonempty product. Integrating over the offsets of total length \(q\) and multiplying by two for each orientation, the \(g\)-fold good convolution has window mass at most \(b_q^{*g}(0)+b_q^{*g}(1)\). Here \(b_q\) is a probability mass function, since \(2q\E M=2\E U=1\).

\emph{Add the other branches.} A fixed set of \(n-g\) bad branches contributes a factor \(p^{n-g}\), since integrating their values only shifts the window for the good branches. The all-bad contribution is at most \(p^n\). Under the additional hypotheses, condition on \(n-1\) of these branches being bad and drop the event on the last one. Its unconditional window mass is at most \(4Q_{h'}(X)\le4q\) by Lemma~\ref{lem:K1}.
\end{proof}

\begin{lemma}\label{lem:atomic-kernel}
For a positive integer \(K\) and \(u=1/K\), \(b_u(d)=(K-|d|)_+/K^2\). At such \(u\),
\begin{align*}
C_1(u)&=2u-u^2, & C_2(u)&=\tfrac43u-\tfrac13u^3,\\
C_3(u)&=\tfrac{11}{10}u-\tfrac1{10}u^5, &
C_4(u)&=\tfrac{302}{315}u+\tfrac19u^3-\tfrac1{45}u^5-\tfrac1{21}u^7.
\end{align*}
\end{lemma}

\begin{proof}
The survival function is \(\PP(M\ge r)=\E(1-V-(r-1)q)_+\). At \(q=1/K\), \(M\) has mass \(1/K\) at each \(r=1,\dots,K-1\), and mass \(1/(2K)\) at each endpoint \(0,K\). Summing over the lengths \(r>|d|\) of the parity allowing \(d\in D_r\) gives \(b_u(d)\). This is the difference law of two independent uniform variables on \(\{0,\dots,K-1\}\). For \(g\ge2\), \(K^{2g} C_g(u)\) is the sum of the coefficients at degrees \(g(K-1)\) and \(g(K-1)+1\) in \((1+z+\dots+z^{K-1})^{2g}\). Expanding \((1-z^K)^{2g}(1-z)^{-2g}\) gives
\[
K^{2g} C_g(u)=
\sum_{t=0}^1\sum_{\ell=0}^{g-1}(-1)^\ell\binom{2g}{\ell}
 \binom{(g-\ell)K+g-1+t}{2g-1}.
\]
The formulas follow for \(g=2,3,4\); for \(g=1\), use \(b_u(0)+b_u(1)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:four-branches}]
It suffices to bound concentration after four branches of each parallel step. The remaining \(n-4\) independent branches shift the window when conditioned upon.

\emph{Geometric regime.} Write \(x=1/256\), \(\rho=499/500\), and use \eqref{eq:schedA} from a level \(k_*\) to be chosen. Index its widths by \(H_j=h_{k_*+j}\), with \(m_j=1+\lfloor j/1000\rfloor\) and \(L_j=4m_j\). If \(Q_{H_j}(\xi_{k_*+j})\le q\) and \(m_jq\le x\), then \(p\le2m_jq\) by \eqref{eq:atomic-bound}. For its \(C_g\) terms we may use the reciprocal upper bound \(u=1/\lfloor1/q\rfloor\le q/(1-q)\), retaining the sharper bound \(p\le2m_jq\). Set \(t=x/(1-x)\) and \(s=2x\). Lemma~\ref{lem:atomic-kernel} gives
\begin{equation}\label{eq:atomic-tail}
\frac{Q_{H_{j+1}}(\xi_{k_*+j+1})}{q}
\le\frac{302/315+t^2/9+4(11/10)s+6(4/3)s^2+8s^3}{1-x}+4s^3
=\frac{546314532633281}{547685203968000}<\rho.
\end{equation}
The final term uses \(4q\,p^3\), valid since \(\xi_k\) is symmetric and \(H_j\ge8\). Starting at \(Q_{H_0}(\xi_{k_*})\le q_*\le x\), this proves \(Q_{H_j}(\xi_{k_*+j})\le q_*\rho^j\). Indeed with \(b=\lfloor j/1000\rfloor\), one has \(m_j\le2^b\) and \(2\rho^{1000}\le2\eu^{-2}<1\).

\emph{Finite induction from level one.} Set \(k_*=116\). In the preceding 115 steps take \(L=0\), decreasing the window by \(2\delta_0=\ln2\) per step. Thus the level-one width is \(h_1=H_0+115\ln2\). By \eqref{eq:hbar} and \(\ln2<7/10\), \(H_0+116\ln2<8.5+116(7/10)=89.7\). Lemma~\ref{lem:level1} gives \(\xi_1\) the law of \(a_\beta\) times a binomial sign sum, with \(2a_\beta=\ln\cosh 2\beta\ge2\beta-\ln2\). For \(\beta\ge45\), \(h_1\le2a_\beta\). Each \(h_1\)-window therefore contains at most one atom. The sum of four fair signs has largest mass \(3/8\), and adding independent signs cannot increase the largest mass. So \(Q_{h_1}(\xi_1)\le3/8\).

Now iterate the all-good bound \eqref{eq:atomic-bound} with \(n=4\). With \(D=100000\), start at \(a_0=3D/8\) and take \(a_{i+1}=\lceil D C_4(a_i/D)\rceil\). Appendix~\ref{app:atomic} gives the exact computation \(a_{115}=386\). Thus \(Q_{H_0}(\xi_{116})\le386/100000<1/256\). Equation \eqref{eq:atomic-tail} and \(H_j\ge8\) give the asserted bound at width one. The conclusions (i)--(iii) follow from Section~\ref{sec:transfer}, with \(q_k=1\) before level 116.
\end{proof}

\appendix
\section{The certificate for Theorem~\ref{thm:main}}\label{app:cert}

The ancillary script \texttt{pei-2026-mk-pm-j-order-certificate.py} (Python~3 standard library only; it runs in under a second) makes every decision in exact rational arithmetic. It encloses \(\eu\) by the partial sums of \(\sum_k1/k!\) with the remainder bound \(2/K!\) after \(K\) terms, and \(\pi\) by Machin's formula \(\pi=16\arctan\frac15-4\arctan\frac1{239}\), whose alternating series give rational lower and upper bounds. It then checks:
\begin{enumerate}
\item the seven inequalities of Lemma~\ref{lem:const} in the form displayed in its proof, at \(x=\frac12(e_{\mathrm{lo}}^2+e_{\mathrm{lo}}^{-2})\le\cosh2\) against \(e_{\mathrm{hi}}\);
\item for \(n=89,90,91\), the sign of \(\pi n(1-8q_1(n))-96\) with the exact \(q_1(n)\), which decides whether \(\Gamma'_n<1\); and \(96<0.9993^2\,\pi_{\mathrm{lo}}\cdot91\,(1-8q_1(91))\), that is \(\Gamma'_{91}<0.9993\);
\item for every \(n\) with \(3\le n\le90\): the exact \(\qh(n)\) of \eqref{eq:qhat}, with \(\mu_m\) computed from its definition by enumerating the pairs \((|S|,|S'|)\); \(K_n=\lfloor1/\qh(n)\rfloor\); \(r_2=c_{K_n,n}\) as the largest coefficient of \((1+t+\dots+t^{K_n-1})^n\) divided by \(K_n^n\); and the tests \(8r_2<1\), \(96<\pi_{\mathrm{lo}}n(1-8r_2)\) and \(96<0.986^2\pi_{\mathrm{lo}}n(1-8r_2)\). The set of \(n\) that pass is \(\{49\}\cup[51,90]\), all of them pass the test with \(0.986\), and every other \(n\) in \([3,90]\) is shown to fail (\(K_n<2\), \(8r_2\ge1\), or \(96>\pi_{\mathrm{hi}}n(1-8r_2)\));
\item for \(n=50\), \(4c_{4,50}>\frac15\).
\end{enumerate}
The decimal values printed by the script, and those in Table~\ref{tab:cert}, are rounded and serve for reading only. An independent implementation, which computes \(c_{k,n}\) by inclusion--exclusion and the constants of Lemma~\ref{lem:const} by rational Taylor bounds, gave the same values and the same set of \(n\).

\begin{table}[ht]
\centering
\small
\begin{tabular}[t]{rcccc}
\(n\) & \(\qh(n)\) & \(K_n\) & \(r_2\) & \(\Gamma''_n\) \\ \hline
49 & 0.19934 & 5 & 0.04017 & 0.9586 \\
50 & 0.23525 & 4 & 0.05029 & 1.0112 \\
51 & 0.19598 & 5 & 0.03938 & 0.9353 \\
52 & 0.23059 & 4 & 0.04932 & 0.9852 \\
53 & 0.19279 & 5 & 0.03863 & 0.9135 \\
54 & 0.22620 & 4 & 0.04840 & 0.9610 \\
55 & 0.18976 & 5 & 0.03793 & 0.8931 \\
56 & 0.22203 & 4 & 0.04754 & 0.9384 \\
57 & 0.18687 & 5 & 0.03726 & 0.8739 \\
58 & 0.21809 & 4 & 0.04672 & 0.9172 \\
59 & 0.18411 & 5 & 0.03662 & 0.8559 \\
60 & 0.21434 & 4 & 0.04594 & 0.8973 \\
61 & 0.18148 & 5 & 0.03602 & 0.8389 \\
62 & 0.21078 & 4 & 0.04519 & 0.8786 \\
63 & 0.17895 & 5 & 0.03545 & 0.8228 \\
64 & 0.20739 & 4 & 0.04448 & 0.8610 \\
65 & 0.17654 & 5 & 0.03490 & 0.8076 \\
66 & 0.20415 & 4 & 0.04381 & 0.8443 \\
67 & 0.17422 & 5 & 0.03438 & 0.7932 \\
68 & 0.20105 & 4 & 0.04316 & 0.8285 \\
69 & 0.17199 & 5 & 0.03388 & 0.7794 \\
70 & 0.19809 & 5 & 0.03364 & 0.7728 \\
\end{tabular}
\qquad
\begin{tabular}[t]{rcccc}
\(n\) & \(\qh(n)\) & \(K_n\) & \(r_2\) & \(\Gamma''_n\) \\ \hline
71 & 0.16985 & 5 & 0.03340 & 0.7664 \\
72 & 0.19526 & 5 & 0.03317 & 0.7601 \\
73 & 0.16779 & 5 & 0.03294 & 0.7539 \\
74 & 0.19254 & 5 & 0.03272 & 0.7479 \\
75 & 0.16580 & 6 & 0.02690 & 0.7205 \\
76 & 0.18993 & 5 & 0.03229 & 0.7363 \\
77 & 0.16389 & 6 & 0.02655 & 0.7098 \\
78 & 0.18742 & 5 & 0.03187 & 0.7252 \\
79 & 0.16204 & 6 & 0.02621 & 0.6996 \\
80 & 0.18500 & 5 & 0.03148 & 0.7145 \\
81 & 0.16025 & 6 & 0.02589 & 0.6898 \\
82 & 0.18268 & 5 & 0.03109 & 0.7043 \\
83 & 0.15853 & 6 & 0.02558 & 0.6804 \\
84 & 0.18044 & 5 & 0.03072 & 0.6945 \\
85 & 0.15686 & 6 & 0.02528 & 0.6713 \\
86 & 0.17827 & 5 & 0.03036 & 0.6851 \\
87 & 0.15524 & 6 & 0.02499 & 0.6626 \\
88 & 0.17619 & 5 & 0.03002 & 0.6760 \\
89 & 0.15367 & 6 & 0.02471 & 0.6542 \\
90 & 0.17417 & 5 & 0.02968 & 0.6673 \\
\end{tabular}
\caption{The level-two start (Theorem~\ref{thm:Msecond}). Here \(\qh(n)\) is the bound of Lemma~\ref{lem:L2}, \(K_n=\lfloor1/\qh(n)\rfloor\), \(r_2=c_{K_n,n}\) and \(\Gamma''_n=4(6/(\pi n(1-8r_2)))^{1/2}\), rounded. The row \(n=50\) fails for this start; Proposition~\ref{prop:beta1} covers it.}\label{tab:cert}
\end{table}

\section{The certificate for Theorem~\ref{thm:lowt} and Proposition~\ref{prop:beta1}}\label{app:lowt}

The ancillary script \texttt{pei-2026-mk-pm-j-order-lowt-certificate.py} (Python~3 standard library only; it runs in about half a minute) makes every decision by an exact comparison of integers or rationals. It bounds \(\pi\) from below by Machin's formula as in Appendix~\ref{app:cert}, \(\eu^x\) from below by partial sums of its series, and \(\ln2\) from above by \(\sum_{k\le120}1/(k2^k)\) plus the tail bound \(1/(121\cdot2^{120})\). It checks:
\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}[t]{rrrcrcc}
\(n\) & \(K^*_n\) & \(K_n\) & \(\bar M_{K_n}\) & \(k_e\) & \(C_n\) & \(\beta_0(n)\) \\ \hline
8 & 69 & 8 & 0.00650379 & 87 & 0.006544 & \(8.31\cdot10^{5}\) \\
9 & 28 & 6 & 0.01316392 & 43 & 0.01317 & \(2.31\cdot10^{4}\) \\
10 & 18 & 5 & 0.01843757 & 31 & 0.01844 & 3855 \\
11 & 14 & 4 & 0.02894498 & 29 & 0.02895 & 512 \\
12 & 11 & 4 & 0.02451854 & 21 & 0.02452 & 658 \\
13 & 9 & 3 & 0.04525156 & 23 & 0.04526 & 67.6 \\
14 & 8 & 3 & 0.04076723 & 19 & 0.04077 & 77.3 \\
15 & 7 & 3 & 0.03671647 & 17 & 0.03672 & 87.7 \\
16 & 6 & 3 & 0.03349252 & 14 & 0.03350 & 98.8 \\
17 & 6 & 3 & 0.03055576 & 13 & 0.03056 & 111 \\
18 & 5 & 2 & 0.07200969 & 16 & 0.07201 & 10.8 \\
19 & 5 & 2 & 0.06795427 & 15 & 0.06796 & 11.2 \\
20 & 5 & 2 & 0.06494206 & 14 & 0.06495 & 11.5 \\
21 & 5 & 2 & 0.06165227 & 13 & 0.06166 & 11.8 \\
22 & 4 & 2 & 0.05913803 & 12 & 0.05914 & 12.2 \\
23 & 4 & 2 & 0.05641617 & 11 & 0.05642 & 12.5 \\
24 & 4 & 2 & 0.05428648 & 11 & 0.05429 & 12.9 \\
25 & 4 & 2 & 0.05199742 & 11 & 0.05200 & 13.2 \\
26 & 4 & 2 & 0.05017069 & 10 & 0.05018 & 13.6 \\
27 & 4 & 2 & 0.04821895 & 10 & 0.04822 & 13.9 \\
28 & 4 & 2 & 0.04663506 & 9 & 0.04664 & 14.3 \\
29 & 3 & 2 & 0.04495130 & 9 & 0.04496 & 14.6 \\
\end{tabular}
\quad
\begin{tabular}[t]{rrrcrcc}
\(n\) & \(K^*_n\) & \(K_n\) & \(\bar M_{K_n}\) & \(k_e\) & \(C_n\) & \(\beta_0(n)\) \\ \hline
30 & 3 & 2 & 0.04356499 & 9 & 0.04357 & 15.0 \\
31 & 3 & 2 & 0.04209763 & 8 & 0.04210 & 15.3 \\
32 & 3 & 2 & 0.04087420 & 8 & 0.04088 & 15.7 \\
33 & 3 & 2 & 0.03958408 & 8 & 0.03959 & 16.0 \\
34 & 3 & 2 & 0.03849648 & 8 & 0.03850 & 16.4 \\
35 & 3 & 2 & 0.03735335 & 8 & 0.03736 & 16.7 \\
36 & 3 & 2 & 0.03638020 & 8 & 0.03639 & 17.0 \\
37 & 3 & 2 & 0.03536032 & 7 & 0.03537 & 17.4 \\
38 & 3 & 2 & 0.03448448 & 7 & 0.03449 & 17.7 \\
39 & 3 & 2 & 0.03356895 & 7 & 0.03357 & 18.1 \\
40 & 3 & 2 & 0.03277655 & 7 & 0.03278 & 18.4 \\
41 & 3 & 2 & 0.03195014 & 7 & 0.03196 & 18.8 \\
42 & 3 & 2 & 0.03122981 & 7 & 0.03123 & 19.1 \\
43 & 3 & 2 & 0.03048014 & 7 & 0.03049 & 19.5 \\
44 & 3 & 2 & 0.02982249 & 7 & 0.02983 & 19.8 \\
45 & 3 & 2 & 0.02913933 & 7 & 0.02914 & 20.2 \\
46 & 3 & 2 & 0.02853654 & 7 & 0.02854 & 20.5 \\
47 & 3 & 2 & 0.02791143 & 6 & 0.02792 & 20.9 \\
48 & 3 & 2 & 0.02735691 & 6 & 0.02736 & 21.2 \\
49 & 2 & 1 & 0.11227518 & 8 & 0.1123 & 4.52 \\
50 & 2 & 1 & 0.11227518 & 8 & 0.1123 & 4.52 \\
\end{tabular}
\caption{The large-\(\beta\) start (Theorem~\ref{thm:lowt}). \(K^*_n\): the least integer whose orbit escapes (Proposition~\ref{prop:contr}, Remark~\ref{rem:kstar}); \(K_n\): the start level; \(\bar M_{K_n}\ge M_{K_n}\): the certified bound; \(k_e\): the level from which \(q_{k+1}\le0.99\,q_k\) holds for the sequence \(\bar q_k\); \(C_n\): the constant with \(q_k\le C_n(0.99)^{k-K_n}\); \(\beta_0(n)\) as in Theorem~\ref{thm:lowt}. All decimals are rounded up.}\label{tab:lowt}
\end{table}
\begin{enumerate}
\item[B.1] \(8+1000/(\eu^8-1)\le417/50\) (inequality \eqref{eq:hbar}); the conditions \eqref{eq:tailcond} with \(\bar x=1/500\), \(\bar\rho=99/100\), \(J=1000\) and \(n=8\).
\item[B.2] For \(8\le n\le50\): \(c_{K,n}\) as the largest coefficient of \((1+t+\dots+t^{K-1})^n\), divided by \(K^n\), by a full expansion that is checked against inclusion--exclusion at the centre; the integer \(K^*_n\) of Table~\ref{tab:lowt}, the escape of its orbit at an index \(e_n\le998\), and the non-escape of the orbit of \(K^*_n-1\) (Remark~\ref{rem:kstar}).
\item[B.3] For \(8\le n\le50\) and \(k=1,2,\dots\): an upper bound \(\bar M_k\ge M_k\), until \(2\bar M_k+8\bar M_k^2\le1/K^*_n\), which defines \(K_n\); the sequence \(\bar q_k\) of the proof of Theorem~\ref{thm:lowt} up to the level \(k_e\) with \(\bar q_{k_e}\le1/1000\), and \(k_e-K_n<1000\); the constant \(C_n\); and \(\beta_0(n)\) with \(c_0\) replaced by its upper bound.
\item[B.4] For the ten values of \(n\) of Proposition~\ref{prop:beta1}: \(\qh(n)\) of \eqref{eq:qhat}, with \(\mu_m\) computed by enumerating the pairs \((|S|,|S'|)\); \(K=\lfloor1/\qh(n)\rfloor\) and \(s_2=c_{K,n}\); the sequence \(s_k\) with \(\alpha_k\le\frac12\) up to the level \(k_e\le18\) with \((k_e+1)s_{k_e}\le\bar x/2\); the conditions \eqref{eq:tailcond} with \(\bar\rho=\frac12\), \(J=1\) and the \(\bar x\) of the proof; and \(\frac7{10}+\eu^{-21/10}/(1-\eu^{-7/10})<1\), \(\ln2<\frac7{10}\).
\item[B.5] Remark~\ref{rem:failB1}: for every other \(n\) with \(8\le n\le50\), no schedule of the grid passes.
\end{enumerate}
\emph{The bound \(\bar M_k\).} The state at level \(k\) consists of upper bounds \(\bar u(x)\ge\PP(e_k=x)\) for the points \(x\) of the coset of \(e_k\) (Lemma~\ref{lem:parity}) with \(|x|\le W_k\), and \(\bar t\ge\PP(|e_k|>W_k)\), all integer multiples of \(2^{-160}\). One level: Lemma~\ref{lem:Z}, applied to the bounds \(\bar u\), with \(\bar t\) added to every \(G(m)\), gives upper bounds for the law of \(Y=e_k\st_0e_k'\) on \([-W_k,W_k]\), and \(\PP(|Y|>W_k)=\PP(|e_k|>W_k)^2\le\bar t^{\,2}\). For \(e_{k+1}=Y_1+\dots+Y_n\), the \(n\)-fold convolution \(\bar y^{*n}\) of these bounds gives \(\PP(e_{k+1}=x)\le\bar y^{*n}(x)+n\bar t^{\,2}\), and the mass of \(\bar y^{*n}\) beyond a cut \(W_{k+1}\), plus \(n\bar t^{\,2}\), bounds \(\PP(|e_{k+1}|>W_{k+1})\); the cut is placed so that this mass of \(\bar y^{*n}\) is at most \(2^{-120}\). Every product is rounded up, and every map is nondecreasing in nonnegative inputs, so each stored number bounds the true one from above, and \(\bar M_k:=\max(\max_x\bar u(x),\bar t)\ge M_k\). As cross-checks the script computes the exact laws of \(e_k\) for \(k\le2\) (\(n\le12\)) or \(k=1\) (all \(n\)) by enumerating pairs, which agree with \(\bar M_k\) to within \(2^{-100}\), and lower bounds for \(M_{K_n}\) with downward rounding and the tails dropped, which agree with \(\bar M_{K_n}\) to within \(10^{-12}\).

The decimal values printed by the script, and those in Table~\ref{tab:lowt}, are rounded up and serve for reading only. An independent implementation, with two-sided fixed-point bounds, binary-power convolutions, an independent tail bound and, for \(n\in\{8,13,18,48\}\), exact laws of \(e_k\) without truncation, reproduced every row of Table~\ref{tab:lowt} and the sequences \(s_k\) of Proposition~\ref{prop:beta1}.

\section{Exact finite induction for Theorem~\ref{thm:four-branches}}\label{app:atomic}

For \(q=a/D\), write \(D=Ka+r\), \(0\le r<a\). Define \(w_\ell=D^2(2q)\PP(M=\ell)\) for \(\ell\ge1\). Integrating \(\PP(M\ge\ell)=\E(1-V-(\ell-1)q)_+\) yields
\[
w_\ell=
\begin{cases}
2a^2 & 1\le\ell<K,\\
a^2+2ar-r^2 & \ell=K,\\
r^2 & \ell=K+1,\\
0 & \ell>K+1.
\end{cases}
\]
Consequently \(B_j:=\sum_{\ell=|j|+1,\,|j|+3,\dots} w_\ell=D^2 b_q(j)\). If \(P=B*B\), symmetry gives
\[
D^8 C_4(q)=\sum_j P_j^2+\sum_j P_jP_{j+1}.
\]
The ancillary script \texttt{pei-2026-mk-pm-j-order-four-branch.py} uses these integer formulas and upward rounding after each update. The successive numerators after \(0,20,40,60,80,100,115\) updates are respectively \(37500,19457,8781,3821,1653,719,386\). It also checks the strict rational inequality in \eqref{eq:atomic-tail}. A separate implementation, using the integrated survival function and an integer-packed fourth power of \(B\), reproduced the same iterates.

{\small\raggedright

}
\end{document}